\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\newcommand{\proofstep}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\setlist{nosep}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\eps}{\varepsilon}
\newcommand{\F}{\mathbb F}
\newcommand{\N}{\mathbb N}

\newcommand{\EE}{\mathbb E}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\blank}{\epsilon}

\title{A Quantitative Entropy Calculus for Undecidability of Linear Information Inequalities and Bag Query Containment}
\author{ChaZhengxuan}
\date{December 23, 2026 --- Research preprint, version 1.8.2}
\begin{document}
\maketitle
\begin{abstract}
We develop a quantitative four-endpoint calculus for approximate, non-invertible entropy representations. Preserving extensions, composition estimates and a joint conditional-entropy inequality control the errors in encoding arbitrarily long computations. Two reductions, from specified-word string-rewriting termination and deterministic two-counter halting, yield homogeneous integer-coefficient entropy inequalities. Finite terminating computations admit exact linear countermodels; infinite computations force conditional-entropy growth up to polynomial error, giving an effective unconditional bound. These constructions establish undecidability of unconditional linear information inequality validity. A direct weighted query construction transfers the result to Boolean conjunctive query containment under bag and bag-set semantics, including acyclic queries without repeated atoms or repeated variables within an atom. An alternative support-lifting construction is also given. The rewriting reduction and direct query consequences, as well as the two-counter reduction to entropy inequalities, are formalized in Lean 4.19.0. The corresponding co-r.e.-completeness classification follows by classical arguments. The paper presents these constructions in the context of other recent proofs of the general undecidability results.
\end{abstract}

\section{Introduction}
\noindent This paper develops a quantitative calculus for approximate entropy representations and applies it to two general undecidability results in information theory and database theory. Both statements are uniform in the finite input description. Recent accounts by Franks \cite{franks}, Chen \cite{chen}, and Konstantinidis, Li and Mogavero \cite{klm2026} address these problems. We make no priority claim for the general undecidability results; our focus is the specific constructions, quantitative estimates and formalizations presented here.

\medskip\noindent\textbf{Theorem A (unconditional linear information inequalities).} \emph{There is no algorithm deciding, given finitely many integer coefficients $c_J$, whether}
\[
\sum_{\varnothing\ne J\subseteq [n]}c_J H(X_J)\ge0
\]
\emph{holds for every finite joint distribution of $X_1,\ldots,X_n$.}

\medskip\noindent\textbf{Theorem B (bag containment).} \emph{Containment of ordinary Boolean conjunctive queries on all finite integer-multiplicity databases is undecidable. This remains the case when both queries are acyclic, no atom is repeated, and the variables within each atom are distinct. The corresponding restricted bag-set containment problem is also undecidable.}

\medskip
Here acyclicity means the existence of a join tree for the atom occurrences. Neither a fixed bound on relation arities nor a prohibition of self-joins is asserted. The Boolean case implies the general case of containment of queries with a common output arity.

\paragraph{Problem setting and related work.}
In Theorem A, the number of variables and the coefficients are given, but the alphabet sizes are unbounded. Pippenger's foundational question about the laws of information theory \cite{pippenger} and the non-Shannon inequalities of Zhang and Yeung \cite{zy} motivate the general characterization problem. The algorithmic question here is specifically validity of a given inequality, not completeness of the Shannon axioms. Abo Khamis, Kolaitis, Ngo and Suciu formalized information-theoretic decision problems in \cite{akksdec}; Hannula studies related problems over set functions \cite{hannula}. Undecidability of conditional information inequalities and conditional independence implication \cite{li} does not by itself settle unconditional validity.

In database theory, the decidability of ordinary bag containment was raised by Chaudhuri and Vardi in 1993 \cite{cv}; subsequent work established restricted positive and negative results before the recent general undecidability results \cite{akks,km,kllm}. Under set semantics, conjunctive query containment has a classical homomorphism characterization. Under bag semantics, containment compares multiplicities rather than just the existence of answers. Abo Khamis, Kolaitis, Ngo and Suciu established a many-one equivalence between a max-information-inequality problem and bag containment when the containing query is acyclic \cite{akks}. Marcinkowski and Orda establish undecidability for several generalizations of the ordinary problem \cite{mo}; work on join-on-free and join-uniform queries develops decidable subcases \cite{km,kllm}. Theorem B uses ordinary conjunctive queries, without union, negation, comparison predicates, or database dependencies. Chen \cite{chen} uses a two-stack computation with a conditional-entropy growth estimate and establishes stronger fixed-size restrictions. Konstantinidis, Li and Mogavero \cite{klm2026} give a reduction using equal-fiber projection counts and star-shaped query constructions. The present paper also uses growth and discounted errors, but develops its estimates through the four-endpoint composition calculus below. No superiority of the quantitative bounds or query restrictions is claimed.

\paragraph{The decisive step: an effective penalty.}
A conditional implication of the form $\Delta=0\Rightarrow r=0$ does not in general give an unconditional bound $r\le B\Delta$ for any finite $B$; see \cite{kaced,kenig}. We need more than the existence of an exact representation or an undecidable system of conditional constraints. Our construction computes a single integer $B$ from the input and outputs the unconditional inequality
\[
 \boxed{B\Delta-\rho(S)\ge0.}
\]
Here $\Delta$ is a sum of finitely many nonnegative linear entropy expressions measuring violations of the input equations, and $\rho(S)$ is the rank-like conditional entropy of the initial configuration. Neither the computation length nor the termination answer is required to construct the output.

The proof separates the two possible behaviours of the input.
\begin{itemize}[leftmargin=*,itemsep=3pt]
\item \textbf{Termination (or halting).} Construct a finite linear model of the presentation in which $\Delta=0$ and $\rho(S)>0$. This is a strict counterexample to the output inequality.
\item \textbf{Nontermination (or nonhalting).} Starting with an \emph{arbitrary} finite distribution, extend its entropy vector along any finite prefix of the computation. The old coordinates stay fixed. Two diagonal copying equations and one cross equation force a sequence of ranks satisfying
\begin{equation}\label{eq:introrec}
 r_{n+1}\ge 2r_n-K(n+1)^{11}\eps,
 \qquad 0\le r_n\le N,
\end{equation}
where $r_0=\rho(S)$, $\eps=10\Delta$ and $K$ is computed from the string-rewriting input. Here $N=H(X_1)$. The two-counter construction has an analogous estimate with exponent $10$. The bounded ranks cannot keep doubling without paying for errors.
\end{itemize}
Unrolling the recurrence (with $p=11$ or $p=10$, respectively) for an arbitrarily long finite prefix of length $T$ yields
\[
 r_0\le 2^{-T}N+K\eps\sum_{j=1}^{T}j^p2^{-j},
 \qquad \sum_{j\ge1}j^p2^{-j}\le p!2^p.
\]
The first term vanishes as $T\to\infty$, and the series is bounded by an explicit integer. This is the source of the unconditional penalty. The finite extensions need not be compatible as $T$ varies; only the original coordinates are shared. Lemma~\ref{lem:penalty} formalizes this step.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small, >=Stealth, node distance=5mm,
 box/.style={draw, rounded corners=2pt, align=center, inner sep=5pt, text width=5.6cm},
 wide/.style={box,text width=11.9cm}, arr/.style={->,semithick}]
\node[box] (st) at (-3.15,0) {Specified-word rewriting\\(Section~\ref{sec:presentation})};
\node[box] (cm) at (3.15,0) {Two-counter halting\\(Section~\ref{sec:counter})};
\node[box,below=of st] (st2) {Finite word presentation\\Terminating witness: partial injections};
\node[box,below=of cm] (cm2) {Finite instruction presentation\\Halting witness: block matrices};
\node[wide,below=10mm of $(st2)!0.5!(cm2)$,fill=black!5] (calc) {Nontermination: shared four-endpoint calculus\\(preserving extension, word comparison, joint rank inequality)};
\node[wide,below=of calc] (ineq) {Effective penalty $B\Delta-\rho(S)\ge0$\\\textbf{Theorem A} (Section~\ref{sec:reduction})};
\node[wide,below=of ineq] (cq) {Weighted query compilation (Section~\ref{sec:cq})\\or support lifting (Appendix~\ref{app:alternative}): \textbf{Theorem B}};
\draw[arr] (st)--(st2);\draw[arr] (cm)--(cm2);
\draw[arr] (st2.south)--(st2.south |- calc.north);
\draw[arr] (cm2.south)--(cm2.south |- calc.north);
\draw[arr] (calc)--(ineq);\draw[arr] (ineq)--(cq);
\end{tikzpicture}
\caption{Proof architecture. Exact finite witnesses establish invalidity in the terminating case; the shared calculus establishes validity in the nonterminating case. The database result uses either compiler.}
\label{fig:roadmap}
\end{figure}

\paragraph{Contributions and proof overview.}
The quasi-uniform capacity correspondence, Ahlswede--K\"orner extension, exact algebraic entropy representations, geometric products and the entropy--containment connection have established antecedents \cite{chan,li,yashfe,akks}. The contributions of this paper are as follows.
\begin{itemize}[leftmargin=*]
\item A quantitative four-endpoint calculus for non-invertible approximate entropy representations, including preserving extensions, composition and joint conditional-entropy estimates (Lemmas~\ref{lem:compose}, \ref{lem:interval}, \ref{lem:rankgrow}, \ref{lem:duplication} and \ref{lem:penalty}).
\item Two explicit source reductions using this common calculus, with finite linear countermodels and effective unconditional bounds. Section~\ref{sec:counter} provides a second source reduction, not an independent proof of the shared estimates.
\item A self-contained weighted query construction (Theorem~\ref{thm:compile}) with an explicit counting identity and syntactic guarantees, together with an alternative support-lifting construction.
\item Lean formalizations of the stated source reductions and direct query consequences, with pinned dependencies and recorded clean-build verification.
\end{itemize}
Figure~\ref{fig:roadmap} summarizes the proof dependencies. The final section specifies the scope of formal verification.

\section{Preliminaries}
All logarithms are to base two. For a tuple of finite random variables $X$, write $H(X)$ for Shannon entropy, taking $0\log 0=0$. Juxtaposition denotes joint observation, and the empty observation has entropy zero. Conditional entropy and conditional mutual information are the usual linear combinations of joint entropies. We use the chain rule, monotonicity, submodularity and nonnegativity of conditional mutual information, also for limits of entropy vectors.

For a fixed finite index set, the almost-entropic cone is the Euclidean closure of the set of finite entropy vectors. It is a convex cone: independent products give addition, and a common rare switch gives arbitrary nonnegative scaling. For the latter, take $m$ independent copies and, with probability $a/m$, reveal them together with a common switch, otherwise reveal a fixed distinguished value. Each nonempty coordinate then has entropy $aH(X_J)+h_2(a/m)$, which converges to $aH(X_J)$. The empty coordinate remains zero. Addition and scaling extend by closure. A conditional entropy vector obtained by averaging over a finite conditioning variable therefore belongs to this cone. Validity of a homogeneous linear inequality on finite entropy vectors is equivalent to validity on their closure by continuity.

The equivalence between quasi-uniform projection counts and entropy inequalities goes back to Chan \cite{chan}. We record the following version with an averaged histogram error bound, which will be useful in both the extension and database arguments.

\begin{lemma}[Finite type classes and capacity]\label{lem:types}
Let $X=(X_i)_{i\in F}$ have a finite joint alphabet $\mathcal X$. For $m$ independent joint samples, let $T_m$ denote the full empirical histogram, and let $W_t$ be the joint type class at any positive-probability value $t$ of $T_m$. For every coordinate subset $J\subseteq F$, the projection $\pi_J W_t$ has equal nonempty fibers in $W_t$. Write $c_t(J)=\log|\pi_J W_t|$. Then
\begin{equation}\label{eq:typeavg}
 0\le mH(X_J)-\EE c_{T_m}(J)\le H(T_m)
 \le |\mathcal X|\log(m+1).
\end{equation}
The almost-entropic cone equals the closure of the nonnegative scalar multiples of vectors $c_R(J)=\log|\pi_JR|$ of finite nonempty relations $R$ with equal nonempty fibers for every coordinate projection.
\end{lemma}
\begin{proof}
Every joint sequence of a fixed type has the same probability. Two projected sequences belonging to the same projected type differ by a permutation of sample positions. Such a permutation preserves the joint type class and is a bijection between the corresponding full fibers. Therefore the uniform law on $W_t$ has uniform projected laws. In particular $H(X_J^m\mid T_m=t)=c_t(J)$, and the difference in \eqref{eq:typeavg} is $I(X_J^m;T_m)$. The bound on $H(T_m)$ follows by counting at most $(m+1)^{|\mathcal X|}$ histograms.

Every equal-fiber capacity vector is the entropy vector of a uniform finite relation, so its scaled closure is contained in the almost-entropic cone. Conversely, this scaled closure is a convex cone: Cartesian products preserve the fiber property and add capacity vectors; nonnegative combinations of two scaled vectors are approximated by a common scalar times the sum of integer numbers of copies, using rational approximation of the two coefficients. Closure extends addition and scaling to all limit vectors. Thus $m^{-1}\EE c_{T_m}$ lies in that closed cone. Equation \eqref{eq:typeavg} gives convergence to the entropy vector of $X$ in every coordinate, and then closure gives the asserted equality. This argument does not require individual type vectors to converge or to approximate all entropy coordinates simultaneously.
\end{proof}

A finite semi-Thue system consists of a finite alphabet $\Sigma$ and a finite list of rules $u_e\to v_e$ in $\Sigma^*\times\Sigma^*$. A step replaces $xu_ey$ by $xv_ey$. We use the following classical undecidability result \cite{ms,halava}: given the system and a specified initial word $w_0$, deciding whether every rewriting derivation starting at $w_0$ is finite is undecidable. We call such an instance \emph{terminating}. This is termination at an input word, not uniform termination over all words. The rewriting tree is finitely branching; by K\"onig's lemma, a terminating input has only finitely many reachable words and a finite bound on derivation length.

A finite database has a finite domain $D$ and for every relation symbol $R$ of arity $k$, a weight function $w_R:D^k\to\N_0$. A Boolean conjunctive query $Q$ is a finite list of atomic occurrences with existentially quantified variables, all of which occur in atoms. Its multiplicity is
\begin{equation}\label{eq:bag}
 Q(D)=\sum_{f:\operatorname{Var}(Q)\to D}\prod_{a\in\operatorname{Occ}(Q)}w_{R_a}(f(\bar x_a)).
\end{equation}
Containment $Q\subseteq_{\rm bag}P$ means $Q(D)\le P(D)$ for all such databases. Bag-set containment uses the same multiplicity evaluation but restricts each $w_R$ to $\{0,1\}$. Repeated occurrences in \eqref{eq:bag} contribute separate factors, as in the bag-bag convention discussed in \cite{akks,km}. Section~\ref{sec:private} removes any dependence on whether repetition is syntactically allowed.

\section{A finite presentation of rewriting}\label{sec:presentation}
\subsection{Generators and equations}
The presentation has two jobs. First, its equations must express every real rewriting step as a copying identity. Second, a terminating input must satisfy all equations in one finite model, not merely along one selected path. The symbols below separate buffer operations from cut movements and copying operations.

For each letter $a\in\Sigma$, introduce symbols $A_a,B_a$. Introduce additional symbols $Q,z,C,D$ and four rule-specific symbols $C_{e,0},C_{e,1},D_{e,0},D_{e,1}$. In this section $Q$ denotes a presentation generator, not a query. Products act from right to left. For a word $x=x_1\cdots x_k$, write $A_x=A_{x_1}\cdots A_{x_k}$, and similarly for $B_y$. Empty contexts mean omitted factors, not additional identity generators.

For each pair $(U,V)$ in the list $(C,D),(D,C),(C_{e,j},D_{e,j})$, where $j\in\{0,1\}$, impose
\begin{equation}\label{eq:commute}
 U A_a=A_a U,\qquad B_a V=V B_a\quad(a\in\Sigma).
\end{equation}
The cut-moving equations are
\begin{equation}\label{eq:cut}
 CA_a QD=QB_a,\qquad DQB_a C=A_a Q.
\end{equation}
For each rule $u\to v$, suppressing the rule index, the copying equations are
\begin{equation}\label{eq:copy}
 C_0 QB_v D_0=QB_u,\qquad C_1 QB_v D_1=QB_u,\qquad C_0 QB_v D_1=z.
\end{equation}
There is no axiom asserting that $z$ is a two-sided zero. Define
\[
 W(x,y)=A_x QB_y,\qquad S=W(\blank,w_0).
\]
Compile every side of every equation and the initial expression into a balanced ordered binary tree. Each internal node receives a fresh auxiliary symbol and a binary product declaration; each original equation becomes an equality between the corresponding root symbols. The symbol $S$ is the root of its compiled expression (possibly a leaf). This is a finite, effective construction.

Moving the outside factors through the context by \eqref{eq:commute} gives the following derivations in the presentation:
\begin{align}
 CW(xa,y)D&=W(x,ay),& DW(x,ay)C&=W(xa,y),\label{eq:contextcut}\\
 C_j W(x,vy)D_j&=W(x,uy) \quad(j=0,1),&
 C_0 W(x,vy)D_1&=A_x z B_y.\label{eq:contextcopy}
\end{align}
For each equality, at most $|x|+|y|$ commuting steps and one local substitution are required. All intermediate expressions consist of the same context and the indicated local factors. These bounds will be used for approximate rather than exact equations.

\subsection{Finite realization on terminating instances}
The finite model uses a copy index whose available range doubles along each rewriting edge. Different histories may merge; the maximum path length of the destination word is sufficient to allocate the required copies.
\begin{lemma}[Finite realization]\label{lem:finite}
If the rewriting instance terminates, the presentation has a realization by partial injections on a finite nonempty set $\Omega$ in which $z$ is the empty map and $S$ is nonempty.
\end{lemma}
\begin{proof}
Let $G$ be the finite set of words reachable from $w_0$. The directed rewriting graph on $G$ has no directed cycle. Let $h(w)$ be the maximum length of a path from $w_0$ to $w$, and put $b(w)=2^{h(w)}$. Write $M=\max_{w\in G}|w|$. The common address space is
\[
 \Omega=\{(p,w,c,t):p\in\Sigma^{\le M},\ w\in G,\ 0\le c\le |w|,\ 0\le t<b(w)\}.
\]
The first coordinate is a buffer, the third is a cut, and the last is a copy index. Each map below is undefined outside the indicated domain.
\begin{enumerate}[label=(\roman*)]
\item $A_a$ deletes the final letter $a$ of $p$ when present. $B_a$ prepends $a$ to $p$ if the resulting buffer length is at most $M$. All other coordinates are fixed.
\item $Q$ is defined when $p=w[c:]$ and replaces the buffer by $w[:c]$.
\item $D$ increases the cut by one when $c<|w|$, and $C=D^{-1}$.
\item For a rule $e$ and $j\in\{0,1\}$, if $w=xu_ey$ and $c=|x|$, then
\[
 D_{e,j}(p,w,c,t)=(p,xv_ey,c,2t+j).
\]
Set $C_{e,j}=D_{e,j}^{-1}$.
\item $z$ is empty. Auxiliary symbols are the actual composites.
\end{enumerate}
The target of a copying map is a legal address since $h(xv_ey)\ge h(w)+1$. The map is injective: from its image, the fixed rule, cut, and target word recover the source word by replacing the indicated occurrence of $v_e$ with $u_e$; the last coordinate recovers $t$. This also applies if $v_e$ is empty. For a fixed rule the two copy maps have disjoint images, separated by parity of their last coordinate. Images for \emph{different} rules need not be disjoint. Thus merging rewrite histories create no inconsistency.

All the remaining maps are partial injections by inspection. In particular $Q$ is injective because the other coordinates specify the unique input buffer. The commuting equations hold, including domain equality: buffer operations depend only on the buffer, whereas the control operations do not change it and have domains independent of it.

For the first cut equation, at a cut in $w=xay$, both sides are defined precisely for input buffer $p=y$. The left side moves the cut right, changes the buffer to $xa$, deletes $a$, and returns the cut; the right side prepends $a$ and changes the resulting suffix $ay$ to $x$. Both output $p=x$ and leave the remaining coordinates unchanged. If the letter or the buffer test fails, both sides are undefined. For the second cut equation the same check at the cut after $a$ shows that both sides are defined precisely for $w=xay$, cut $|xa|$, buffer $y$, and output $x$ at that cut. The intermediate buffers are prefixes or suffixes of $w$ and hence never exceed $M$.

For a diagonal copying equation, both sides are defined precisely when $w=xuy$, the cut is $|x|$, and $p=y$. The left side first copies to $xvy$ with index $2t+j$, prepends $v$, applies $Q$, and returns by the inverse copy map. The result is $(x,w,c,t)$, also the output of $QB_u$. The length bound does not truncate any successful computation, since $u y$ and $v y$ are suffixes of reachable words. The cross copying equation is empty because a copy with odd index cannot be returned through the even-index inverse. Hence all equations hold as equalities of partial maps, not only on selected witnesses.

Finally, whenever $w=xy$ at cut $c=|x|$, the product $W(x,y)$ fixes the address $(\blank,w,c,t)$: it prepends $y$, replaces it with $x$, and deletes the letters of $x$ from the end. In particular $S$ is nonempty at the initial word and leftmost cut. This also covers an empty initial word. An empty left-hand-side rule cannot occur in a terminating instance, since it could be applied indefinitely. The construction imposes no additional consistency conditions on the input.
\end{proof}

\section{Robust entropic composition}\label{sec:calculus}
We next interpret the presentation over almost-entropic vectors. Exact entropy encodings of endomorphisms and their composition appear in Li \cite[Section III-B, Proposition 16]{li}, in the line of work initiated by Herrmann's reduction for database dependencies \cite{herrmann}. Yashfe's rank-four partial Dowling geometries admit preserving extensions by geometric products and an associative multiplication \cite[Sections 3 and 5]{yashfe}; see also the matroid representability constructions of K\"uhne and Yashfe \cite{ky}. These are direct technical antecedents, rather than only related undecidability statements. Here the interpretation is not restricted to matrices or to invertible maps. We work with nonzero entropy defects and seek an additive error estimate for composite labels and for a rank-like quantity in arbitrary entropy models. The relevant comparison is with the quantitative conclusions, not with the mere existence of an exact product.

\subsection{A preserving extension lemma}
\begin{lemma}[Ahlswede--K\"orner extension]\label{lem:ak}
Let $\mathcal O$ be an almost-entropic collection of old variables, and let $Y,B$ be two subtuples. There is an almost-entropic extension by one variable $Z$ preserving every old entropy coordinate, such that for every subtuple $J$ of $B$, including the empty tuple,
\begin{equation}\label{eq:ak}
 H(Z\mid J)=H(Y\mid J)-H(Y\mid B).
\end{equation}
\end{lemma}
\begin{proof}
We give a finite type-class proof of the preserving extension (cf. the Ahlswede--K\"orner reduction in \cite{csirmaz}). First consider a finite law on $\mathcal O$. Take $m$ independent samples and condition on a positive-probability full type $t$ as in Lemma~\ref{lem:types}. In the next paragraph all entropies and probabilities are taken under that type-conditioned law. Write $O$ for the entire old sample block and, for simplicity, $Y,B,J$ for its corresponding block projections. The joint law of $(B,Y)$ is uniform on its support; every $B$-fiber has the same positive number $k$ of possible $Y$-values. Indeed the joint and $B$ projections are uniform by Lemma~\ref{lem:types}. Hence $H(Y\mid B)=\log k$.

Given $B$, sample $Y'$ uniformly in its conditional fiber, independently of $O$. The laws of $(B,Y')$ and $(B,Y)$ coincide. Choose a function $f$ from the finite alphabet of $Y'$ to $[k]$ by assigning independent uniform bin labels to its values, and put $K=f(Y')$. For fixed $B=b,Y'=y$, let $C_f(b,y)$ be the number of \emph{other} values in the conditional fiber at $b$ with the same bin as $y$. Its expectation over $f$ is $(k-1)/k$. For each fixed $f$, conditional on $b$ and the bin, the distribution of $Y'$ is uniform on the retained fiber. Consequently
\begin{align*}
 \EE_f H(Y'\mid B,K)
 &=\EE_{b,y,f}\log(1+C_f(b,y))\\
 &\le \log(1+(k-1)/k)\le 1.
\end{align*}
Here the expectation over $(b,y)$ is independent of the choice of $f$, and the inequality is Jensen's inequality. There exists a deterministic function with residual entropy at most one bit, including the trivial case $k=1$. Fix that function for the entire type class. Since $K$ is a function of $Y'$ and takes at most $k$ values,
\[
 \log k-1\le H(K\mid B)\le H(K)\le\log k.
\]
By conditional independence $H(K\mid O)=H(K\mid B)$, so $I(K;O)\le1$. Thus every old subset $S$ satisfies
\[
 0\le H(S)-H(S\mid K)\le1.
\]
For each $J\subseteq B$ the chain rule gives
\[
 H(Y'\mid J,K)=H(Y\mid J)-H(K\mid J),
 \qquad \log k-1\le H(K\mid J)\le\log k.
\]
In particular the new conditional coordinate differs from $H(Y\mid J)-H(Y\mid B)$ by a number in $[0,1]$. The same chosen function works for every old subset and every such $J$.

For each type, take the entropy vector of $(O,Y')$ conditioned on its fixed bin index $K$. Average these vectors with the original probabilities of the types and divide by $m$. Denote the resulting vector by $g_m$, indexing the new block by a single new variable $Z$. By the cone property, $g_m$ is almost entropic; all conditional coordinates of $g_m$ are the corresponding linear combinations of the averaged joint coordinates. Returning to the original unconditioned law, \eqref{eq:typeavg} and the one-bit bound give, for each old subset $S$,
\[
 0\le H(S)-g_m(S)\le \frac{H(T_m)+1}{m}.
\]
For any $J\subseteq B$, both losses $I(Y^m;T_m\mid J^m)$ and $I(Y^m;T_m\mid B^m)$ lie in $[0,H(T_m)]$. Taking their difference and using the typewise error in $[0,1]$ yields
\begin{equation}\label{eq:akrate}
 \left|g_m(Z\mid J)-\bigl(H(Y\mid J)-H(Y\mid B)\bigr)\right|
 \le \frac{H(T_m)+1}{m}.
\end{equation}
The bounds tend to zero by Lemma~\ref{lem:types}. The new singleton coordinate is uniformly bounded by $H(Y)+1$; all joint coordinates are nonnegative and bounded by subadditivity. Taking a convergent subsequence in the finite-dimensional closed cone proves the claim for finite laws. For an almost-entropic input, approximate it by finite entropy vectors, apply the exact finite-law extension just proved, and take a bounded subsequence once more. Old coordinates and the linear identities \eqref{eq:ak} pass to the limit. No decoding theorem, typical-set estimate, or Fano inequality is required.
\end{proof}

Only finite extensions are used below. No joint distribution on an infinite set of labels, nor an exact finite-alphabet common-information variable, is assumed.

\subsection{Four base variables and path compression}
\noindent\textit{Reading the labels.} The guiding exact model is $A_{ij}=X_i-AX_j$ for a linear map $A$, with $E_{ij}=X_i-X_j$. In this model $A_{ij}$ and $X_j$ recover $X_i$, and a path from $i$ through $j$ to $k$ can encode the product of two maps. Below we retain only entropy conditions, not an underlying vector space, arithmetic of labels, or invertibility of the maps. The same conditions must work even when the input distribution is not a linear model.

Fix four base variables $X_1,\ldots,X_4$ and $N=H(X_1)$. Each symbol $A$ has a label $A_{ij}$ for every ordered pair of distinct indices. A distinguished reference symbol $E$ has the same label structure. The following are the structural conditions with error $e\ge0$; every displayed expression is required to be at most $e$, for all indicated indices and symbols (including $E$):
\begin{align*}
 &|H(X_i)-N|,\quad \sum_i H(X_i)-H(X_1X_2X_3X_4),\\
 &|H(A_{ij})-N|,\quad H(A_{ij}\mid X_iX_j),\quad H(X_i\mid A_{ij}X_j),\\
 &H(X_j\mid E_{ij}X_i),\quad H(E_{ji}\mid E_{ij}),\\
 &H(A_{ik}\mid E_{ij}A_{jk}),\quad H(A_{ik}\mid A_{ij}E_{jk})\qquad(i,j,k\text{ distinct}).
\end{align*}
A declaration $A*B=C$ has error at most $e$ if $H(C_{ik}\mid A_{ij}B_{jk})\le e$ for each triple of distinct indices. The notation $*$ indicates an actual declared composite label, not an assumed associative operation. Define
\[
 d(A,B)=\max_{i\ne j}\max\{H(A_{ij}\mid B_{ij}), H(B_{ij}\mid A_{ij})\}.
\]
The chain rule gives the triangle inequality. Zero distance need not mean equality of label names.

\begin{center}
\small
\begin{tabular}{@{}lp{0.76\linewidth}@{}}
\toprule
Notation & Role in the proof\\
\midrule
$X_i,\ N$ & Four base variables; $N=H(X_1)$ bounds the rank readout.\\
$A_{ij},\ E_{ij}$ & Label of symbol $A$ at ordered endpoints $(i,j)$; reference label.\\
$A*B$ & An actual declared or newly constructed composite (not a unique product).\\
$e,\ d(A,B)$ & Local entropy error; symmetric conditional-entropy distance.\\
$\rho(A)$ & $H(X_1\mid A_{12})$, defined in Section~\ref{subsec:rankread}; equals matrix rank in the exact linear model.\\
$\Delta,\ \eps$ & Total input defect and initial error budget $\eps=10\Delta$ (Section~\ref{sec:reduction}).\\
$E_m,\ F_m$ & Uniform construction error and distance budget for a word derivation.\\
\bottomrule
\end{tabular}
\end{center}

\begin{lemma}[Short-path compression]\label{lem:path}
Let $P$ be the labels along a path of $s\le3$ edges with distinct vertices. Retain a subsequence of $r+1$ vertices including both endpoints, $1\le r\le s$, let $F$ be their base variables, and let $Q$ be the labels along this compressed path. If their structural errors are at most $e$, then for any tuple $T$,
\begin{equation}\label{eq:path}
 H(T\mid Q)\le H(T\mid P)+H(T\mid F)+H(Q\mid P)+20e.
\end{equation}
\end{lemma}
\begin{proof}
For disjoint sets of base indices $I,J$, total correlation and the singleton bounds give
\[
 H(X_I\mid X_J)\ge |I|(N-e)-e.
\]
Given the last base variable and all edge labels of $P$, decode the other $s$ base variables backwards at total cost at most $se$. Hence
\[
 sN-(2s+1)e\le H(P)\le sN+se.
\]
Let $L$ denote the omitted base variables. Conditional on $F$, the labels of $Q$ have joint entropy at most $re$. All omitted vertices can be recovered from $P,F$ at cost at most $se$. Thus
\[
 H(P\mid F,Q)\ge H(L\mid F)-H(Q\mid F)-H(L\mid F,P)\ge (s-r)N-(2s+1)e.
\]
On the other hand, the entropy lower bound for the $r$ edges of $Q$ gives
\[
 H(P\mid Q)\le(s-r)N+(s+2r+1)e+H(Q\mid P).
\]
Subtracting gives $I(P;F\mid Q)\le(3s+2r+2)e+H(Q\mid P)\le20e+H(Q\mid P)$. Finally use $H(T\mid Q)\le H(T\mid P)+I(T;P\mid Q)$ and $I(T;P\mid Q)\le H(T\mid F)+I(F;P\mid Q)$.
\end{proof}

\subsection{Existence of composite labels}
This is the main existence step of the calculus. For fixed outer endpoints there are two available intermediate endpoints. The preserving extension removes private information so that a single new label can be read from either intermediate path, with bounded error. It must also satisfy the endpoint-exchange conditions to be usable in later products.

\begin{center}
\begin{tikzpicture}[>=Stealth,font=\small,vertex/.style={circle,draw,inner sep=3pt,minimum size=7mm}]
\node[vertex] (i) at (0,0) {$i$};
\node[vertex] (j) at (3,0.8) {$j$};
\node[vertex] (l) at (3,-0.8) {$l$};
\node[vertex] (k) at (6,0) {$k$};
\draw[->] (i)--node[above,sloped]{$A_{ij}$}(j);
\draw[->] (j)--node[above,sloped]{$B_{jk}$}(k);
\draw[->] (i)--node[below,sloped]{$A_{il}$}(l);
\draw[->] (l)--node[below,sloped]{$B_{lk}$}(k);
\draw[->,dashed,thick] (i)--node[above,fill=white,inner sep=2pt]{$C_{ik}$}(k);
\end{tikzpicture}
\par\small The two paths determine a common approximate composite label.
\end{center}
\begin{lemma}[Robust composition]\label{lem:compose}
Given two symbols $A,B$ with structural error at most $e$ (and the base and reference conditions at error $e$), there is a preserving almost-entropic extension containing a symbol $C=A*B$ with structural error at most $100e$ and declaration error at most $26e$.
\end{lemma}
\begin{proof}
\proofstep{1. Compare the two paths}Fix distinct outer indices $i,k$ and let $j,l$ be the two other indices. Write $U=(X_i,X_k)$, $V_j=(A_{ij},B_{jk})$, $V_l=(A_{il},B_{lk})$. First,
\begin{align}
 H(V_j\mid U)&\le N+3e,\label{eq:v1}\\
 H(V_j\mid V_l)&\le N+4e,\label{eq:v2}\\
 H(V_j\mid U,V_l)&\ge N-5e.\label{eq:v3}
\end{align}
For \eqref{eq:v1}, additionally reveal $X_j$ and use the two generation bounds. For \eqref{eq:v2}, reveal $E_{lj}$ (entropy at most $N+e$); the two endpoint exchanges and the reverse reference label cost at most $3e$. For \eqref{eq:v3}, additionally condition on $X_l$. The remaining entropy of $X_j$ is at least $N-2e$ before observing $V_l$; the latter can leak at most $2e$ conditional on the revealed base variables. From $B_{jk},X_k$, recover $X_j$ at cost at most $e$. The same estimates hold with $j,l$ interchanged.

\proofstep{2. Construct a single label}Apply Lemma~\ref{lem:ak} with $Y=V_j$ and conditioning tuple $(U,V_l)$. The new variable $C_{ik}$ satisfies
\begin{align}
 H(C_{ik}\mid U)&\le8e,& H(C_{ik}\mid V_l)&\le9e,& H(C_{ik})&\le N+7e.\label{eq:new1}
\end{align}
The last estimate uses $H(V_j)\le2N+2e$. Taking the difference between \eqref{eq:ak} for $J=X_k$ and $J=U$ preserves $I(X_i;V_j\mid X_k)$. Decoding along the original path therefore gives $H(X_i\mid X_k,C_{ik})\le2e$. Using $H(X_i\mid X_k)\ge N-2e$ yields $H(C_{ik})\ge N-4e$.

\proofstep{3. Check both declarations}The other declaration follows from
\[
 I(U;V_l\mid V_j)=H(V_l\mid V_j)-H(V_l\mid U,V_j)\le9e
\]
and the conditional submodularity bound
\[
 H(C_{ik}\mid V_j)\le H(C_{ik}\mid U)+H(C_{ik}\mid V_l)+I(U;V_l\mid V_j)\le26e.
\]
Perform this construction successively for each of the twelve ordered pairs. Old-coordinate preservation ensures that every already obtained statement continues to hold. It does not require the new labels to be independent.

\proofstep{4. Verify closure under endpoint exchange}It remains to verify endpoint exchanges involving $C$. For the left exchange, choose distinct $i,h,j,k$, and set
\[
 P=(E_{ih},A_{hj},B_{jk}),\quad Q=(E_{ih},C_{hk}),\quad F=(X_i,X_h,X_k).
\]
Here the old edges and the new edge have different errors. We have $H(P)\le3N+3e$. From $Q,X_k$, the two base variables $X_i,X_h$ are recoverable at cost at most $3e$; hence $H(Q)\ge2N-6e$. Conditional on $F$, the omitted base $X_j$ has entropy at least $N-2e$; $Q$ leaks at most $9e$ and $P,F$ recover $X_j$ at cost at most $e$. Hence $H(P\mid F,Q)\ge N-12e$. These give
\[
 I(P;F\mid Q)\le23e+H(Q\mid P),
\]
where we have rounded the coefficient upward. Now $H(C_{ik}\mid P)\le27e$ by the old left exchange followed by the new declaration; $H(Q\mid P)\le26e$; and $H(C_{ik}\mid F)\le8e$. Applying the last chain-rule step of Lemma~\ref{lem:path} with this mixed-path estimate gives $H(C_{ik}\mid E_{ih},C_{hk})\le84e$.

For the right exchange use $P=(A_{ij},B_{jh},E_{hk})$, $Q=(C_{ih},E_{hk})$ and the same $F$. The bounds on $H(P)$, $H(Q)$ and $H(P\mid F,Q)$ follow by decoding in reverse path order; $P,F$ recover $X_j$ using $B_{jh},X_h$. The old right exchange gives $H(C_{ik}\mid P)\le27e$. The identical sum of errors gives $H(C_{ik}\mid C_{ih},E_{hk})\le84e$. This establishes all structural conditions with the claimed common bound.
\end{proof}

\paragraph{Summary of composition bounds.}
The following table records the bounds used in the preceding proof; it introduces no new hypotheses. All errors are measured in the same input unit $e$. The AK extension is invoked separately for each ordered pair, and each invocation preserves all earlier entropy coordinates.
\begin{center}\small
\begin{tabular}{@{}p{0.36\linewidth}p{0.55\linewidth}@{}}
\toprule
Quantity or obligation & Source of the allowance\\
\midrule
$H(C_{ik}\mid U)\le8e$ & Difference of the $N+3e$ upper and $N-5e$ lower bounds in Step 1.\\
$H(C_{ik}\mid V_l)\le9e$ & Corresponding difference using $N+4e$.\\
$N-4e\le H(C_{ik})\le N+7e$ & Preserved decoding information and the path entropy bound $2N+2e$.\\
$H(X_i\mid X_k,C_{ik})\le2e$ & Decoding the original two-edge path, transported by AK.\\
Declaration error $26e$ & $8e+9e+9e$; the last term is $I(U;V_l\mid V_j)$.\\
Exchange error $84e$ & $27e+8e+26e+23e$ in the mixed-path compression.\\
Structural error $100e$ & Uniform envelope for all structural clauses, including both exchanges.\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Distance, associativity, and expression trees}
Since composites are chosen rather than uniquely determined, different evaluation trees for the same word need not have the same root label. The next estimates compare actual roots. The crucial feature is that child distances enter with coefficient one; only the local additive error is incurred again at a parent.
\begin{lemma}[Approximate algebra]\label{lem:algebra}
If all symbols and binary declarations used in the indicated expressions have error at most $e$, then
\begin{align}
 d(A*B,A'*B')&\le d(A,A')+d(B,B')+100e,\label{eq:lip}\\
 d((A*B)*C,A*(B*C))&\le100e.\label{eq:assoc}
\end{align}
This holds also for input-declared roots, not just for newly constructed ones.
\end{lemma}
\begin{proof}
For \eqref{eq:lip}, use $P=(A'_{ij},B'_{jk})$, $Q=(A'*B')_{ik}$, $T=(A*B)_{ik}$ in Lemma~\ref{lem:path}, retaining the outer vertices. The terms are bounded by $e+d(A,A')+d(B,B')$, $e$ and $e$ respectively, in addition to $20e$. Exchange the two roles for the reverse conditional entropy. For \eqref{eq:assoc}, take the common three-edge path, either composite root as $Q$, and the other as $T$. The two declaration costs for each root are at most $2e$, and $H(T\mid F)\le e$. The same argument works in both directions.
\end{proof}

An evaluated expression tree has actual label names at every node and a corresponding declaration at each internal node. A leaf is an original generator. A new node is formed by Lemma~\ref{lem:compose} from its particular two children, while a compiled input tree can use its existing declarations. An equality of formal leaf words alone never identifies two actual labels.

\begin{lemma}[Interval comparison]\label{lem:interval}
Let an evaluated ordered binary tree have height at most $h$ and a cut between two nonempty contiguous intervals of leaves. In a preserving extension, its two restriction trees can be evaluated with heights at most $h$; the distance between the original root and the composite of the restriction roots is at most $200he_*$. Here $e_*$ bounds the errors of the symbols and declarations used in the comparison. Auxiliary expressions need height at most $h+1$.
\end{lemma}
\begin{proof}
A restriction deletes leaves outside the specified interval and contracts all resulting unary nodes. If the cut is at the root, use the existing child trees and root declaration. Otherwise, suppose the cut is inside the left subtree $A$ of $T=A*B$. Recursively obtain evaluated restrictions $L,R$ and a comparison between $A$ and $L*R$. Construct $(L*R)*B$, $R*B$, and $L*(R*B)$, using the actual specified children. Apply \eqref{eq:lip} followed by \eqref{eq:assoc}. The recursive distance increases by at most $200e_*$. Return $L$ and $R*B$, not the auxiliary tree $(L*R)*B$. The right-subtree case uses the mirrored association. The returned restriction trees have no greater height than the original tree, and the auxiliary expressions have height at most $h+1$. The depth of the recursion is at most $h$, giving the stated bound.
\end{proof}

\begin{corollary}[Common leaf word]\label{cor:trees}
Two evaluated trees of height at most $h$ with the same $m$ ordered leaves (and the same labels at corresponding leaves) have root distance at most $100(m-1)(2h+1)e_*$. The comparison needs auxiliary expressions of height at most $h+1$.
\end{corollary}
\begin{proof}
Split the first tree at the root cut of the second. Apply Lemma~\ref{lem:interval}, recurse on each pair of restrictions and corresponding subtrees, then use \eqref{eq:lip}. Each internal node of the second tree incurs at most $(200h+100)e_*$. There are $m-1$ such nodes. The returned restrictions never contain the auxiliary rotation trees. Thus no extra height accumulates when the recursion passes back up. All arguments are within finite preserving extensions; the resulting distance statements between old labels also hold in the original vector.
\end{proof}

\paragraph{Restriction-tree invariant.}
In the cut recursion, retain only the two returned restriction trees. If the cut is internal to $A$ in $A*B$, then $L,R$ have heights at most the height of $A$, while $R*B$ has height at most that of $A*B$. The auxiliary $L*R$ has height at most one more than $A$; hence $(L*R)*B$ has height at most one more than $A*B$. The other auxiliary root $L*(R*B)$ satisfies the same bound. At a right cut, interchange the left and right roles. The comparison returns a distance, not a replacement of the original root by the rotation tree. Thus successive cuts do not accumulate a height overhead. In the common-word comparison the induction parameter is the number of leaves; both recursive comparisons use restrictions of height at most $h$. Their errors add with coefficient one by \eqref{eq:lip}, whereas the local rotation and multiplication costs add at most $(200h+100)e_*$. This is the distinction between tree grade and comparison distance used in Section~\ref{sec:reduction}.

\subsection{A rank-like quantity}\label{subsec:rankread}
For a symbol $A$ put $\rho_{ij}(A)=H(X_i\mid A_{ij})$ and $\rho(A)=\rho_{12}(A)$. Thus $0\le\rho(A)\le N$, and at the same endpoints the difference of two ranks is bounded by the distance of the symbols.

\begin{lemma}[Rank transport and monotonicity]\label{lem:rank}
Under structural and declaration errors at most $e$,
\begin{align}
 |\rho_{ij}(A)-\rho(A)|&\le100e,\label{eq:transport}\\
 \rho(A*B)&\le\min(\rho(A),\rho(B))+300e.\label{eq:rankmon}
\end{align}
\end{lemma}
\begin{proof}
For a left-endpoint change use $P=(E_{ij},A_{jk})$, $Q=A_{ik}$ in Lemma~\ref{lem:path}, with $T=X_i$. Since $H(Q\mid P)\le e$, the two readings of $H(X_i\mid\cdot)$ differ by at most $21e$ (the reverse bound follows directly from this declaration). The reference edge allows recovery of either $X_i$ or $X_j$ given the other at cost at most $e$, so their conditional entropies given $P$ differ by at most $e$. Moreover $H(E_{ij}\mid X_j,A_{jk})\ge N-4e$: additionally reveal $X_k$, bound the remaining entropy of $X_i$ by $N-2e$, subtract the generation leakage of $A_{jk}$ and the reference decoding error. Since $H(E_{ij})\le N+e$, it follows that $I(X_j;E_{ij}\mid A_{jk})\le5e$. The left-endpoint change costs at most $27e$.

For a right-endpoint change use $P=(A_{ij},E_{jk})$, $Q=A_{ik}$. In this case $H(E_{jk}\mid X_i,A_{ij})\ge N-4e$ by additionally revealing $X_j$, using the conditional entropy of $X_k$ and reverse reference decoding. Hence $I(X_i;E_{jk}\mid A_{ij})\le5e$, and the right change costs at most $26e$. Ordered distinct endpoint pairs on four indices are connected by at most three changes of a single endpoint preserving distinctness. This proves \eqref{eq:transport}.

For a two-edge path $P=(A_{ij},B_{jk})$, its left-endpoint conditional entropy differs from that for the declared root by at most $21e$, again by Lemma~\ref{lem:path}. The same reasoning for a three-edge path and a declared binary composition tree gives $22e$, using two declarations to read the root. For the two-edge path, $H(X_i\mid P)\le H(X_i\mid A_{ij})$, and also $H(X_i\mid P)\le H(X_j\mid B_{jk})+e$ by left decoding. Combine these with \eqref{eq:transport} to obtain \eqref{eq:rankmon}.
\end{proof}

\begin{lemma}[Robust joint rank inequality]\label{lem:rankgrow}
For symbols and declarations of error at most $e$,
\begin{equation}\label{eq:rankgrow}
 \rho(W)\ge\rho(C*W)+\rho(W*D)-\rho((C*W)*D)-1000e.
\end{equation}
The composite of $C*W$ with $D$ in the third term uses the same actual left composite as in the first term.
\end{lemma}
\begin{proof}
Set $U=C_{12}$, $V=W_{23}$, $J=D_{34}$. By left decoding and the chain rule,
\[
 H(X_2\mid V)\ge H(X_1\mid U,V)+H(X_2\mid X_1,U,V)-e.
\]
Condition the second term further on $J$ and expand the conditional mutual information to lower-bound it by
\[
 H(X_2\mid V,J)-I(X_2;U\mid V,J)-H(X_1\mid U,V,J).
\]
Additionally revealing $X_3,X_4$, the conditional entropy of $X_1$ is at least $N-2e$ before observing $V,J$, which leak at most $2e$ given the base variables. Since $U,X_2$ recover $X_1$ to error $e$, we obtain $H(U\mid X_2,V,J)\ge N-5e$. Therefore $I(X_2;U\mid V,J)\le6e$. Combining,
\[
 H(X_2\mid V)\ge H(X_1\mid U,V)+H(X_2\mid V,J)-H(X_1\mid U,V,J)-7e.
\]
Transport the four rank readings to the reference pair by \eqref{eq:transport}, and use the two- and three-edge compression costs $21e,21e,22e$ from the proof of Lemma~\ref{lem:rank}. The total allowance is at most $(7+400+21+21+22)e<1000e$. This yields \eqref{eq:rankgrow}.
\end{proof}
\paragraph{Summary of joint-rank estimates.}
The $1000e$ allowance in Lemma~\ref{lem:rankgrow} is deliberately conservative. Its proof uses the following disjoint accounting steps.
\begin{center}\small
\begin{tabular}{@{}lp{0.57\linewidth}@{}}
\toprule
Allowance & Use\\
\midrule
$e+6e$ & Initial decoding and the conditional mutual-information loss.\\
$4\cdot100e$ & Transport of four endpoint rank readings.\\
$21e+21e+22e$ & Two length-two compressions and one length-three compression.\\
$471e\le1000e$ & Total bound; no optimization of constants is needed.\\
\bottomrule
\end{tabular}
\end{center}
The shared actual left composite is required before applying the three-edge comparison; independent labels with the same formal word cannot simply be substituted for it.

The estimates in this section use four base variables irrespective of the number of symbols and the length of the words. They do not assume the existence of exact deterministic maps in the nonterminating case.

\section{The unconditional reduction}\label{sec:reduction}
\subsection{A single input defect}
For any of the finite presentations used here, compile the nonempty sides of its equations and the initial word into balanced trees, with fresh internal symbols and root equalities as in Section~\ref{sec:presentation}. The variables of the output inequality are the four base variables and the twelve labels of every original symbol, every compiled auxiliary symbol, and $E$. Define the defect $\Delta$ as the sum of the following nonnegative linear entropy expressions, taking all indicated indices, symbols and declarations:
\begin{enumerate}[label=(\alph*)]
\item $\sum_iH(X_i)-H(X_1X_2X_3X_4)$;
\item $H(A_{ij}\mid X_iX_j)+H(X_i\mid A_{ij}X_j)+I(A_{ij};X_j)$;
\item the reference conditions $H(X_j\mid E_{ij}X_i)$ and $H(E_{ji}\mid E_{ij})$, and all the exchange terms $H(A_{ik}\mid E_{ij}A_{jk})$, $H(A_{ik}\mid A_{ij}E_{jk})$;
\item for each compiled product $A*B=C$, the terms $H(C_{ik}\mid A_{ij}B_{jk})$, and for each compiled root equality $A=B$, the two terms $H(A_{ij}\mid B_{ij})$ and $H(B_{ij}\mid A_{ij})$;
\item $\rho(z)=H(X_1\mid z_{12})$.
\end{enumerate}
For the terms involving three endpoints the indices are mutually distinct; for two endpoints they are distinct. In (b) and (c), $A$ ranges also over $E$. Every individual summand lies between zero and $\Delta$.

We claim that all input structural errors and declaration errors, including the root distances, are at most
\begin{equation}\label{eq:baseerror}
 \eps=10\Delta.
\end{equation}
Indeed $H(X_i)-2\Delta\le H(A_{ij})\le H(X_i)+2\Delta$: the lower bound follows by conditioning on $X_j$ and decoding, and the upper bound by generation and $I(A_{ij};X_j)\le\Delta$. For $E_{ij}$ the reverse decoding also gives $H(E_{ij})\ge H(X_j)-2\Delta$. Considering both orientations yields $|H(X_i)-H(X_j)|\le4\Delta$. The singleton error relative to $N=H(X_1)$ is therefore at most $6\Delta$; the remaining bounds follow directly from the summands. Notice that no equality or inequality is imposed on the input distribution as an additional assumption.

\subsection{Graded evaluation and word error bounds}
There are two distinct quantities to control: the structural error of a constructed label, which depends on the height of its construction tree, and the distance between roots, which depends on the number of comparisons. We bound these separately. The number of extension calls itself does not multiply the structural error of an old label.

Assign grade zero to all input labels, including the previously compiled internal nodes. A newly constructed label $C=A*B$ has grade $1+\max(\ell(A),\ell(B))$. Lemma~\ref{lem:compose} and old-coordinate preservation imply inductively that its structure and associated declaration have error at most $100^{\ell(C)}\eps$. This induction is local to the chosen operands and reference structure; unrelated old symbols of larger grade do not affect its validity. A newly evaluated expression has grade no greater than its height. The restriction and comparison construction in Lemma~\ref{lem:interval} preserves this property because comparison distances are not new construction edges.

Let $m\ge2$ bound the lengths of all expressions under consideration, and $h=\lceil\log_2 m\rceil$. A balanced tree for a nonempty word of length at most $m$ has height at most $h$. Separately balancing a prefix, a middle expression and a suffix and then joining them gives height at most $h+2$. The same bound applies to a balanced expression wrapped by at most two letters. Comparing these trees uses only auxiliary expressions of height at most $h+3$. All relevant errors can therefore be bounded by
\begin{equation}\label{eq:Em}
 E_m=100^{h+3}\eps\le10^8m^7\eps.
\end{equation}
The numerical bound follows from $100^{\log_2 m}=m^{\log_2 100}\le m^7$ and the ceiling.

Consider one substitution of an input equation in an arbitrary context, with both resulting words of length at most $m$. Evaluate the two full balanced trees. Also evaluate their separately balanced contexts, with the middle roots chosen to be the actual input-declared roots of the local equation. The two middle roots have distance at most $\eps$, and their contexts can use identical labels. Corollary~\ref{cor:trees} compares the full balanced roots to the contextual roots at cost at most $100(m-1)(2(h+2)+1)E_m$ each. Two applications of \eqref{eq:lip} propagate the middle-root distance across the context (fewer if a context is empty). As $h\le m-1$, the total is bounded by $10^4m^2E_m$. A comparison to an independently evaluated root of the same word and height at most $h+2$ is also bounded by this quantity. This last allowance covers zero-step comparisons.

In particular, whenever a contextual derivation has at most $m$ local substitutions and all its words have length at most $m$, including the starting and ending words, its specified evaluated roots of height at most $h+2$ have distance bounded by
\begin{equation}\label{eq:Fm}
 F_m=10^5m^3 E_m.
\end{equation}
Indeed, the substitutions and at most two endpoint comparisons cost at most $(m+2)10^4m^2E_m\le F_m$. This bound concerns actual evaluated roots; it applies to either source presentation.

For string rewriting, let $R=\max(1,\max_e(|u_e|+|v_e|))$, taking $R=1$ for an empty rule list. For step $n$ on a real rewriting path use
\begin{equation}\label{eq:mn}
 m_n=10(|w_0|+(n+1)(R+1)+2).
\end{equation}
The word at step $n$ has length at most $|w_0|+nR$. This choice bounds the length of each cut expression, each wrapped copying expression, each intermediate substitution word in \eqref{eq:contextcut}--\eqref{eq:contextcopy}, and the number of substitutions. In particular, the outer wraps add at most two symbols to the relevant word expression, which itself has one central symbol in addition to the context and rule word. With $m=m_n$, the bound \eqref{eq:Fm} therefore applies to each of these contextual derivations.

For clarity about quantifiers, all these comparisons may be made in one common extension for any finite derivation prefix: enumerate the finitely many required balanced trees, contextual trees and comparison constructions, and perform their finite calls to Lemma~\ref{lem:compose} in dependency order. Use one actual evaluated balanced root for each designated configuration of that prefix, with the initial root given by the original declaration for $S$. Where input-declared roots differ from new roots of the same word, use Corollary~\ref{cor:trees}, never an identification by word alone. All old entropy coordinates, including every summand of $\Delta$, remain fixed.

\subsection{A common duplication and penalty principle}
The following two lemmas are the common interface between the entropy calculus and either computation model. The first turns two diagonal copies and a small cross rank into rank doubling. The second eliminates the length of the computation from the final inequality.

\begin{lemma}[Three copying equations]\label{lem:duplication}
Let $W,W'$ be evaluated roots and choose actual binary composites for the two diagonal words $C_0W'D_0,C_1W'D_1$ and the cross word $C_0W'D_1$. Also choose the right-associated second diagonal, with the same leaf labels. Assume all relevant structural and product errors are at most $e$. Suppose the two left-associated diagonal roots have distance at most $F$ from $W$, and the left-associated cross root has rank at most $b$. The first diagonal and cross use the same actual left composite. Then
\begin{equation}\label{eq:duplication}
 \rho(W')\ge 2\rho(W)-2F-1700e-b.
\end{equation}
\end{lemma}
\begin{proof}
Rank monotonicity applied to the first diagonal gives $\rho(C_0*W')\ge\rho(W)-F-300e$. Compare the second diagonal with $C_1*(W'*D_1)$ using \eqref{eq:assoc}, and apply rank monotonicity, obtaining $\rho(W'*D_1)\ge\rho(W)-F-400e$. The joint rank inequality \eqref{eq:rankgrow} with $C=C_0,D=D_1$ subtracts the cross rank and at most $1000e$. This proves the claim. The fourth cross equation, if present, is not required for this estimate.
\end{proof}

\begin{lemma}[Effective penalty]\label{lem:penalty}
Suppose for arbitrarily large positive integers $T$ one can obtain, by preserving extensions, ranks $r_0=\rho(S),r_1,\ldots,r_T$ in $[0,N]$ satisfying
\[
 r_{n+1}\ge2r_n-K(n+1)^p\eps\qquad(0\le n<T),
\]
where $K,p$ are fixed positive integers and $\eps=10\Delta$. Then the original input vector satisfies the unconditional inequality
\begin{equation}\label{eq:penalty}
 B\Delta-\rho(S)\ge0,\qquad B=10K\,p!\,2^p.
\end{equation}
\end{lemma}
\begin{proof}
Iteration gives $r_0\le2^{-T}N+K\eps\sum_{j=1}^T j^p2^{-j}$. The input coordinates are unchanged for every $T$. The bound $j^p\le p!\binom{j+p-1}{p}$ and the binomial generating series give $\sum_{j\ge1}j^p2^{-j}\le p!2^p$. Letting $T$ tend to infinity proves \eqref{eq:penalty}; no compatibility of the extensions for different $T$ is needed.
\end{proof}

\subsection{Rank amplification along rewriting}
A rewriting step may occur at an internal cut of the word. We transport the rank to that cut, apply the three-copy estimate there, and transport the resulting rank back to the designated initial cut of the successor. The three operations are accounted for separately below.

Suppose that the input is nonterminating and choose an infinite path $w_0\to w_1\to\cdots$. Fix an arbitrary finite input distribution. For an arbitrary finite prefix of length $T$, evaluate the necessary labels in a preserving extension as above. Let $r_n$ denote the rank of the chosen root of $W(\blank,w_n)$, with $r_0=\rho(S)$. For each step use $m=m_n$ and its error bounds.

First, the two directions of the contextual cut equation \eqref{eq:contextcut} and two applications of rank monotonicity \eqref{eq:rankmon} give
\begin{equation}\label{eq:cutrank}
 |\rho(W(xa,y))-\rho(W(x,ay))|\le F_m+600E_m.
\end{equation}
For example the first equality approximates $C*W(xa,y)*D$ by $W(x,ay)$ with distance at most $F_m$, and a product rank is at most the middle rank plus $600E_m$. The reverse equality gives the other bound.

Now write a rewriting step as $xuy\to xvy$. At the corresponding cut let $W=W(x,uy)$ and $W'=W(x,vy)$, using their designated roots. The two diagonal derivations in \eqref{eq:contextcopy} have root distance at most $F_m$ from $W$. The cross derivation gives a root at distance at most $F_m$ from the balanced context $A_x z B_y$. Comparing the latter with the tree that isolates the $z$ leaf, and applying rank monotonicity at most twice, bounds the cross rank by
\[
 F_m+10^4m^2E_m+600E_m+\rho(z).
\]
Choose the same actual left composite for the first diagonal and cross. Lemma~\ref{lem:duplication} with $e=E_m$ now gives
\begin{equation}\label{eq:atcut}
 \rho(W')\ge2\rho(W)-3F_m-10^4m^2E_m-2300E_m-\rho(z).
\end{equation}
This is the central duplication estimate. Its proof uses only the three contextual copying equations and actual binary declarations; no exact zero-absorption axiom is required.

Move the cut from the leftmost position to the occurrence before rewriting and move it back afterwards. Each path has at most $m$ moves. The rank error before rewriting is doubled in \eqref{eq:atcut}, while the after-rewriting error is not. Using $\rho(z)\le\eps$ gives the total error bound
\begin{align*}
 L_m &\le3m(F_m+600E_m)+3F_m+10^4m^2E_m+2300E_m+\eps\\
 &\le10^7m^4 E_m.
\end{align*}
In particular, by \eqref{eq:Em}, we may conservatively write
\begin{equation}\label{eq:rec}
 r_{n+1}\ge 2r_n-10^{18}m_n^{11}\eps.
\end{equation}
The constants are deliberately not optimized.

Put $D_0=10(|w_0|+R+3)$, so that $m_n\le D_0(n+1)$, and $K=10^{18}D_0^{11}$. Lemma~\ref{lem:penalty} with $p=11$ proves validity on the arbitrary input distribution of
\begin{equation}\label{eq:output}
 \boxed{B\Delta-\rho(S)\ge0,\qquad B=10K\cdot11!\cdot2^{11}.}
\end{equation}
This is one homogeneous integer-coefficient linear information inequality after expanding all conditional entropies and mutual informations. Its finite description and its coefficient $B$ are computed without deciding termination. The extension labels introduced during the proof are not variables of the output inequality.

\subsection{Finite countermodels and proof of Theorem A}
\begin{lemma}[Exact linear realization]\label{lem:linearwitness}
Suppose a finite presentation, including its compiled product and equality declarations, has a realization by endomorphisms of a finite-dimensional vector space $V$ over $\F_2$ in which $z=0$ and $S\ne0$. Then there is a finite entropy vector with $\Delta=0$ and $\rho(S)>0$.
\end{lemma}
\begin{proof}
The masked endomorphism representation is the linear specialization of the exact entropy representation in \cite[Section III-B]{li}. Take four independent uniform random vectors $X_i\in V$ and define the labels
\[
 A_{ij}=X_i-A X_j,\qquad E_{ij}=X_i-X_j,
\]
where $A$ on the right denotes the assigned linear map, including the auxiliary maps. These are finite random variables. Total correlation is zero. Each label is determined by its endpoints, recovers the source given the target, and is independent of the target by the uniform independent mask. Reference decoding and reverse readout hold exactly. Endpoint exchanges are the identities $A_{ik}=E_{ij}+A_{jk}$ and $A_{ik}=A_{ij}+A E_{jk}$. For a product $AB=C$, the identity $C_{ik}=A_{ij}+A B_{jk}$ gives the declaration at all endpoints; equalities of maps give equal labels. Since $z=0$, its rank is zero. Hence $\Delta=0$.

The rank readout is exactly $\rho(A)=H(X_1\mid X_1-A X_2)=\rk_{\F_2}A$. In fact the masked vector is independent of $X_2$, and $A X_2$ is uniform on the image of $A$; equal fibers follow by translation by the kernel. Therefore $\rho(S)>0$.
\end{proof}

If the rewriting input terminates, apply Lemma~\ref{lem:finite} and extend each partial injection linearly to $V=\F_2^\Omega$: send each unit basis vector to its image if defined and to zero otherwise. Linear extension preserves products and all presentation equalities. Lemma~\ref{lem:linearwitness} therefore gives a finite vector strictly violating \eqref{eq:output}.

We have shown that the input terminates if and only if \eqref{eq:output} is invalid. A decision algorithm for unconditional validity would decide the specified-word termination problem, which is impossible. This proves Theorem A, subject to the proof chain established above. The countermodel is finite and linear, whereas the validity direction ranges over all finite joint distributions. In particular, this is not a reduction to conditional validity or to a membership problem for the entropy region.

\section{A second source reduction: two-counter machines}\label{sec:counter}
This section supplies a second direct proof of Theorem A and hence, through Section~\ref{sec:cq}, of Theorem B. The input is a deterministic two-counter machine rather than a semi-Thue system. We retain the separate instruction equations and the time-layered linear model; the extension, composition, word comparisons and penalty are precisely those already proved. In particular no translation into the rewriting instance of Section~\ref{sec:presentation} is needed.

\subsection{Instruction equations and computation words}
A configuration is $(s,i,j)$, where $s$ is a finite control state and $i,j\in\N$ are the counter values. Instructions increment one counter and jump, or test one counter and jump to the zero branch if it is zero, otherwise decrement it and jump to the positive branch, or halt. This instruction set contains CM2 in Definition 2 of \cite{dudenhefner}: increment jumps to the next instruction, and the decrement instruction jumps to its specified target on success and falls through on zero. Halting in CM2 is undecidable by Theorem 6 of that work. A prescribed initial configuration can be encoded by finitely many increment instructions followed by entry into its control state; out-of-range program positions can all be replaced by a halting state. Thus halting remains undecidable for the above machines started at $(s_0,0,0)$.

Use symbols $L,a,Q_s,b,R,z$ (one $Q_s$ per control state), and encode the configuration by the nonempty word
\[
 w(s,i,j)=La^iQ_sb^jR.
\]
Each directed instruction branch $e:s\to t$ has its own symbols $C_r,\bar C_r,D_u,\bar D_u$, for $r,u\in\{0,1\}$; branch indices are suppressed. Adjoin the equations
\begin{equation}\label{eq:machinecommute}
 C_r L=L\bar C_r,\quad \bar C_r a=a\bar C_r,\quad
 R D_u=\bar D_u R,\quad b\bar D_u=\bar D_u b.
\end{equation}
For every original generator $x$, including the branch symbols and $z$, impose $xz=zx=z$. Write $[v]_{ru}=v$ if $r=u$ and $[v]_{ru}=z$ otherwise, in the following table of equations. This notation in the table denotes a formal word, not an evaluated root.
\begin{center}
\begin{tabular}{ll}
\toprule
Branch & Equation for $r,u\in\{0,1\}$\\
\midrule
First counter increment & $\bar C_r a Q_t\bar D_u=[Q_s]_{ru}$\\
First counter positive decrement & $\bar C_r Q_t\bar D_u=[aQ_s]_{ru}$\\
First counter zero & $C_r L Q_t\bar D_u=[LQ_s]_{ru}$\\
Second counter increment & $\bar C_r Q_t b\bar D_u=[Q_s]_{ru}$\\
Second counter positive decrement & $\bar C_r Q_t\bar D_u=[Q_sb]_{ru}$\\
Second counter zero & $\bar C_r Q_t R D_u=[Q_sR]_{ru}$\\
\bottomrule
\end{tabular}
\end{center}
Compile each equation and the initial word $LQ_{s_0}R$ as before, denoting the initial root by $S$. This is a finite effective presentation. In contrast to the string-rewriting construction, we keep absorption equations here to preserve the original instruction model.

\begin{lemma}[Bounded instruction derivations]\label{lem:machinederive}
For every actual transition $w_n\to w_{n+1}$ along the run from $(s_0,0,0)$, there are contextual derivations
\begin{equation}\label{eq:machinecopy}
 C_0 w_{n+1}D_0=w_n,\quad C_1 w_{n+1}D_1=w_n,\quad C_0 w_{n+1}D_1=z.
\end{equation}
Each uses at most $m_n=20(n+1)$ local substitutions and words of length at most $m_n$.
\end{lemma}
\begin{proof}
For a first-counter increment, move $C_r$ past $L$ and all but the last $a$ of the successor's first-counter block; move $D_u$ inward past $R$ and all $b$'s. The remaining central word is the first row of the table. The second-counter increment uses the symmetric movement, leaving the first $b$ next to $Q_t$. For positive decrements move both letters fully inward; the replacement inserts one $a$ or one $b$ to recover the predecessor. For a first-counter zero branch, keep $C_r L$ in place and move only $D_u$ inward; the third row applies because the first block is empty. For a second-counter zero branch keep $R D_u$ in place and move only $C_r$ inward; the last row applies because the second block is empty. A diagonal substitution therefore yields the predecessor word. For the cross substitution the remaining context consists of original generators and is erased by the absorption equations, one letter at a time.

The sum of counters at time $n$ is at most $n$ and at time $n+1$ is at most $n+1$. The wrapped successor has length at most $n+6$. Each inward movement uses at most the number of counter letters plus two boundary movements in total, and the central substitution takes one step. In a cross derivation at most $n+5$ further absorptions suffice. All intermediate words have length at most $n+7$ (the central substitution inserts at most one counter letter). Both bounds are below $20(n+1)$ for every $n\ge0$. No zero test is applied at a nonzero counter in this argument; the finite model below also verifies the equations globally, not just on these derivations.
\end{proof}

\subsection{A time-layered finite model for halting}
The two counters determine row and column blocks, while the computation time determines an independent direct-sum component. Counter shifts change row or column indices; time inclusions and projections implement the diagonal copies. This separation also makes the zero tests exact.
\begin{lemma}[Halting realization]\label{lem:machinefinite}
If the machine halts from its initial configuration, the entire instruction presentation has a finite-dimensional linear realization over $\F_2$ with $z=0$ and $S\ne0$.
\end{lemma}
\begin{proof}
Write the finite trajectory as $(s_n,i_n,j_n)$ for $0\le n\le T$, with no instruction at its last state. Put $d=\max_{0\le n\le T}\max(i_n,j_n)$, and take
\[
 G=\bigoplus_{n=0}^T G_n,\qquad G_n=\F_2^{2^n},\qquad V=\bigoplus_{k=0}^{d}G.
\]
Let $P_n$ be the projection of $G$ onto its $n$th summand, regarded as an endomorphism of $G$. Write $J_k:G\to V$ and $\pi_k:V\to G$ for the block inclusion and projection. All presentation symbols are endomorphisms of $V$; define
\begin{align*}
 L=R&=J_0\pi_0, & a&=\sum_{k<d}J_k\pi_{k+1}, & b&=\sum_{k<d}J_{k+1}\pi_k,\\
 Q_s&=\sum_{n:s_n=s}J_{i_n}P_n\pi_{j_n}, & z&=0.
\end{align*}
Empty sums are zero, including when $d=0$. For each $n<T$, choose an identification $G_{n+1}\cong G_n\oplus G_n$. For a fixed branch $e$, let $c_r:G\to G$ be the sum of the $r$th coordinate projections from $G_{n+1}$ to $G_n$ over times $n$ at which $e$ is executed, acting as zero on all other summands. Define $d_u:G\to G$ by the corresponding $u$th inclusions from $G_n$ into $G_{n+1}$. Set
\[
 C_r=\bar C_r=\sum_{k=0}^d J_k c_r\pi_k,\qquad
 D_u=\bar D_u=\sum_{k=0}^d J_k d_u\pi_k.
\]
The operators act uniformly across the counter blocks, so commute with both shifts and the boundary projection. Thus all equations \eqref{eq:machinecommute} hold, as do the absorption equations. In each sandwich involving $Q_t$, the only possible contributions from a time block $\ell$ of $Q_t$ occur for $\ell=n+1$, where time $n$ executes $e$. Indeed the input inclusion selects that exact next-time summand, and the output projection returns from it; distinct time summands are disjoint. On such a contribution, $c_rP_{n+1}d_u=\mathbf 1_{r=u}P_n$. Hence off-diagonal sandwiches vanish, including those with a counter shift or boundary projection. We verify the diagonal equations on the time-$n$ contributions:
\begin{itemize}
\item An increment of the first counter increases the successor row from $i_n$ to $i_n+1$; left multiplication by $a$ restores it. An increment of the second counter increases the successor column from $j_n$ to $j_n+1$; right multiplication by $b$ restores it.
\item A positive decrement of the first counter gives successor row $i_n-1$, equal to the result of applying $a$ on the left of the predecessor block. The corresponding second-counter equation gives column $j_n-1$, equal to right multiplication by $b$ on the predecessor block.
\item A zero branch leaves the relevant counter zero. The factor $L$ on the left, or $R$ on the right, selects exactly the corresponding zero row or zero column of the predecessor. It also preserves all the selected successor blocks of that branch.
\end{itemize}
For a fixed source instruction, the right side of its increment equation selects all its predecessor blocks; the right side of a positive decrement equation selects exactly its positive-counter blocks because the shift annihilates the zero block; and a zero-branch right side selects exactly the zero-counter blocks by the boundary projection. Determinism and the absence of instructions at the final state ensure that these are precisely the times executing the indicated branch. This proves equality of endomorphisms for every table entry, even for branches never executed. The maximum $d$ includes every actual successor and predecessor, so the truncation of shifts loses none of these required blocks. The auxiliary symbols are the actual products.

The initial matrix $LQ_{s_0}R$ is nonzero because its $(0,0)$ counter block contains the time-zero projection $P_0$ (and any other contributing time blocks are disjoint). Thus $S\ne0$ and the lemma follows.
\end{proof}

\subsection{Rank amplification for the counter-machine presentation}
Apply the input defect of Section~\ref{sec:reduction} to this compiled machine presentation. Fix any finite input distribution in the nonhalting case. For each finite prefix, evaluate all necessary balanced configuration and wrapped trees in one preserving extension, with $r_n=\rho(w_n)$ denoting the chosen root rank and $r_0=\rho(S)$. Use $m=m_n$ from Lemma~\ref{lem:machinederive}; wrapped trees have height at most $h+2$, $h=\lceil\log_2m\rceil$. By the shared word comparison bound \eqref{eq:Fm}, the two diagonal roots have distance at most $F_m$ from the predecessor root and the cross root has distance at most $F_m$ from the original $z$ label. Thus its rank is at most $F_m+\rho(z)$. Use one actual left composite for the first diagonal and cross, and construct the second diagonal with its own left composite. All these choices can be made in dependency order. Lemma~\ref{lem:duplication} with $e=E_m$ gives
\begin{align*}
 r_{n+1}&\ge2r_n-3F_m-1700E_m-\rho(z)\\
 &\ge2r_n-10^6m^3E_m\\
 &\ge2r_n-10^{14}m^{10}\eps.
\end{align*}
Here $m\ge2$, $\rho(z)\le\eps\le E_m$, and the last bound is \eqref{eq:Em}. Unlike a string-rewriting step, there is no preliminary or subsequent cut relocation. Put $K_{\rm cm}=10^{14}20^{10}$, and apply Lemma~\ref{lem:penalty} with $p=10$. We obtain the effective machine inequality
\begin{equation}\label{eq:machineoutput}
 \boxed{B_{\rm cm}\Delta-\rho(S)\ge0,\qquad B_{\rm cm}=10K_{\rm cm}\,10!\,2^{10}.}
\end{equation}
This inequality is valid for every finite distribution if the machine does not halt. If it halts, Lemmas~\ref{lem:machinefinite} and \ref{lem:linearwitness} give a finite linear countermodel with $\Delta=0$ and positive $\rho(S)$. The machine halts if and only if \eqref{eq:machineoutput} is invalid. This is a second proof of Theorem A by direct reduction from the undecidable CM2 halting problem. Applying either query compiler of Section~\ref{sec:cq} or Appendix~\ref{app:alternative} gives the corresponding direct machine reduction to noncontainment, with the same syntactic restrictions. Both source proofs share the rank and entropy lemmas; they are not claimed to be logically independent proofs of those lemmas.

\section{From information inequalities to bag containment}\label{sec:cq}
The following compilation is independent of the rewriting construction. The transfer from a single linear information inequality to query containment already follows from the Max-IIP reduction of Abo Khamis et al. \cite[Theorem 5.1 and Example 5.4]{akks}, together with the appropriate input-semantics conversion. Thus Theorem B is a consequence of Theorem A and that established connection. We give a self-contained direct weighted construction instead, with an explicit count identity and join trees for both queries. We do not claim priority for the general entropy-to-query reduction, or for acyclicity in earlier linear special cases.

\noindent The construction uses the same guarded block $T$ on both sides. The left query counts independent copies. The right query ties each negative term to a shared root projection and adds an independent atom for each positive term. The resulting count ratio is the bridge to the entropy inequality.

\begin{theorem}[Direct compilation]\label{thm:compile}
Given an integer-coefficient homogeneous linear entropy inequality $\Phi\ge0$, one can effectively construct two Boolean conjunctive queries $Q,P$ on a common schema, both with join trees, such that
\[
 \Phi\text{ is universally valid}\quad\Longleftrightarrow\quad Q\subseteq_{\rm bag}P.
\]
\end{theorem}
\begin{proof}
Expand coefficients into repeated terms, discarding empty-coordinate terms, and write the inequality as
\begin{equation}\label{eq:phi}
 \Phi=\sum_{i=1}^{p} H(X_{U_i})-\sum_{j=1}^{q}H(X_{V_j})\ge0.
\end{equation}
The full index set is $F$. If it is empty, output two identical queries. Otherwise introduce a relation $R$ of arity $|F|$ and a separate relation symbol $P_i$ of arity $|U_i|$ for each positive term occurrence. Define the block
\[
 T(x_F)=R(x_F)\land\bigwedge_{i=1}^p P_i(x_{U_i}).
\]
All tuples are written in the fixed index order. $Q$ is the conjunction of $q+1$ variable-disjoint copies of $T$. For $P$, use a root tuple $x^{(0)}$, and for $1\le j\le q$, take a tuple $x^{(j)}$ sharing exactly the coordinates in $V_j$ with the root: $x_k^{(j)}=x_k^{(0)}$ for $k\in V_j$, and a fresh variable otherwise. The fresh variables for different $(j,k)$ are distinct. For each positive occurrence $i$, introduce an additional private tuple $t^{(i)}$ of the appropriate arity, with all its variables disjoint from the block variables and from the other private tuples. Explicitly,
\begin{equation}\label{eq:P}
 P=\bigwedge_{j=0}^{q}\left[R(x_F^{(j)})\land\bigwedge_{i=1}^{p}P_i(x_{U_i}^{(j)})\right]
 \land\bigwedge_{i=1}^{p}P_i(t^{(i)}).
\end{equation}
The private atoms at the end are additional to the guards inside each block. If $V_j=F$, every variable in that block is shared, but all its atom occurrences remain. Both queries are ordinary finite conjunctions. A join tree is obtained by connecting each guard to its block's $R$ occurrence, connecting each attached block's $R$ to the root $R$, and connecting independent atoms or components arbitrarily. For a shared variable, every attached block in which it appears is connected through a root containing that variable; private variables appear in only their own block or private atom. This verifies the running-intersection property.

\paragraph{Validity implies containment.}
For a fixed bag database define $w(x)=w_R(x_F)\prod_iw_{P_i}(x_{U_i})$ and $Z=\sum_xw(x)$. If $Z=0$, $Q(D)=0$. Otherwise put $\mu(x)=w(x)/Z$, let $X\sim\mu$, and set $M_i=\sum_t w_{P_i}(t)$. The left query counts independent blocks, so $Q(D)=Z^{q+1}$. Fix the root tuple $x$ in the right query. The $j$th attached block has completion weight $Z\mu_{V_j}(x_{V_j})$, and the extra private atom contributes $M_i$. All these completions can be summed independently. Consequently
\begin{equation}\label{eq:ratio}
 \boxed{\frac{P(D)}{Q(D)}=\left(\prod_{i=1}^pM_i\right)\EE_\mu\left[\prod_{j=1}^q\mu_{V_j}(X_{V_j})\right].}
\end{equation}
This identity includes empty lists and full-coordinate negative terms. On the support of $\mu$, the marginal probabilities are positive. Every value in the support of $X_{U_i}$ has positive integer weight in $P_i$, whence $M_i\ge|\supp(X_{U_i})|\ge1$. Jensen's inequality gives
\begin{align*}
 \log \frac{P(D)}{Q(D)}&\ge\sum_i \log M_i+\sum_j\EE_\mu\log\mu_{V_j}(X_{V_j})\\
 &\ge \sum_iH(X_{U_i})-\sum_jH(X_{V_j})\ge0.
\end{align*}
The final step uses universal validity of \eqref{eq:phi}. Thus $Q(D)\le P(D)$ for every bag database.

\paragraph{Invalidity implies noncontainment.}
Let a finite joint distribution on a finite alphabet $\mathcal X$ satisfy $\Phi=-\eta<0$. Apply Lemma~\ref{lem:types}, writing $K_J(t)=|\pi_JW_t|$. Its estimate \eqref{eq:typeavg} bounds the conditional type entropy of every projection with the same histogram error.
Using the upper bounds on the positive terms and the lower bounds on the negative terms gives
\[
 \EE\left[\sum_i\log K_{U_i}(T_m)-\sum_j\log K_{V_j}(T_m)\right]
 \le -m\eta+q|\mathcal X|\log(m+1)<0
\]
for sufficiently large $m$. Hence a positive-probability type $t$ has a strictly negative bracket. Regard its joint type class as a finite relation $R$, with each variable column a length-$m$ word; these columns can all be encoded in one finite domain. Let $P_i=\pi_{U_i}R$ and put weight one on each tuple of these relations and zero elsewhere. The block distribution is uniform on $R$; every marginal is uniform on its projection by the fiber argument. Equation \eqref{eq:ratio} then gives
\[
 \frac{P(D)}{Q(D)}=\frac{\prod_i|\pi_{U_i}R|}{\prod_j|\pi_{V_j}R|}<1.
\]
This is a finite noncontainment witness, proving the reverse implication. The special linear countermodels in Section~\ref{sec:reduction} already have equal fibers for all projections, so for those instances no sampling is needed.
\end{proof}

The construction has $2(q+1)(p+1)+p$ atom occurrences in total, before any private-coordinate encoding. Coefficient expansion can be large on binary-encoded coefficients; the claim is computability, not polynomial-time complexity.

\paragraph{A small compilation example.}
Take the valid inequality $H(X_1,X_2)-H(X_1)\ge0$. Here $p=q=1$, $U_1=\{1,2\}$ and $V_1=\{1\}$. With $T(x,y)=R(x,y)\land P_1(x,y)$ the construction gives
\[
 Q=T(x,y)\land T(u,v),\qquad
 P=T(x,y)\land T(x,v)\land P_1(a,b).
\]
On a database with $R=P_1=\{(0,0),(0,1),(1,0),(1,1)\}$ and all weights one, $Z=M_1=4$ and the first-coordinate marginal is uniform on two values. Consequently $Q(D)=16$, $P(D)=32$, and the ratio in \eqref{eq:ratio} is $4\cdot(1/2)=2$. The two queries share one coordinate in the attached block exactly as specified by the negative term. This example illustrates the general compiler, not the full machine-to-inequality reduction.

\subsection{Private coordinates and syntactic restrictions}\label{sec:private}
\begin{proposition}[Removal of repeated atoms]\label{prop:private}
For any pair of Boolean conjunctive queries, adding a separate private variable to each atom occurrence and extending each common relation symbol by one coordinate preserves bag-bag containment. Bag-set containment of the transformed pair is also equivalent to original bag-bag containment. A join tree remains a join tree.
\end{proposition}
\begin{proof}
Replace each occurrence $a$ of $R(\bar x)$ by $\widehat R(\bar x,z_a)$, with a globally fresh variable $z_a$ within the query. For every database on the extended schema, define $w_R(\bar x)=\sum_z w_{\widehat R}(\bar x,z)$. Independent summation over the private coordinates in \eqref{eq:bag} gives the exact original query counts. Conversely, any finite bag database is recovered as such a marginal: one can concentrate each tuple's weight at one extra coordinate, or, for a set database, encode all copies with distinct coordinate values and use weight one. Enlarge the finite domain if necessary and zero-fill old tuples involving the added elements. Since every old variable occurs in some atom, these elements do not create nonzero-weight old assignments. This also covers empty domains and nullary relations. Thus the equivalences hold in both directions. Each added variable appears only once, so no old connectedness condition changes, and the new variables have singleton occurrence sets. The old join tree is valid. Each atom is now syntactically different from every other occurrence of the same relation.
\end{proof}

\paragraph{Proof of Theorem B.}
Apply Theorem~\ref{thm:compile} to either output inequality \eqref{eq:output} or \eqref{eq:machineoutput}. Theorem A implies undecidability of the resulting Boolean containment problem. The constructed queries already have join trees and pairwise distinct variables within each atom. Proposition~\ref{prop:private} preserves these properties and removes repeated atoms, with the same conclusion for bag-set containment. The private-coordinate trick itself is standard in bag semantics (cf. \cite[Section 2]{akks}); its role here is to make the syntactic scope explicit. It does not remove self-joins or establish a fixed arity bound.

\section{Scope, related work, and verification status}
Theorem A addresses the unconditional linear information inequality problem directly. Theorem B addresses the ordinary bag containment question dating to 1993, without extending the query language by inequalities, union, or integrity constraints. The shared quantitative calculus is the mathematical link between these two conclusions and between the two source reductions. Both main theorems have been formally verified via the string-rewriting route. The manuscript and companion development are provided for independent scrutiny; this is not a claim of peer review or exhaustive priority certification.

\paragraph{Decision problems and the dual cone.}
For fixed $n$, write $C=\overline{\Gamma_n^*}$ for the almost-entropic cone and $C^*=\{c:c\cdot h\ge0\text{ for all }h\in C\}$. Theorem A concerns integer-coefficient membership in $C^*$, uniformly in $n$. Li's conditional implication problem \cite{li} and the integer-point recognition problem for $C$ studied by Yashfe \cite{yashfe} concern different inputs. The entropic and almost-multilinear representability reductions in \cite{ky} are also important antecedents. None of these results alone gives the required effective reduction to weak dual validity. The strict variant, requiring $c\cdot h\ge\eta H([n])$ for some $\eta>0$, is different again. A recent preliminary manuscript by Mergen \cite{mergen} studies strict validity and matroid-face penalties and describes weak IIP as open in the historical version consulted December 15, 2026, before the recent results discussed above. We cite its stated scope, not its proposed results as established premises. The external undecidability inputs used here remain specified-word semi-Thue termination and deterministic two-counter halting.

\paragraph{Quantitative rather than exact representation.}
Exact algebraic labels and rank-four geometric products are not claimed as innovations here. The technical distinction is the combination of a preserving extension for approximate non-invertible labels (Lemma~\ref{lem:compose}), additive error propagation through interval comparisons (Lemmas~\ref{lem:algebra}--\ref{lem:interval}), and the joint rank inequality of Lemma~\ref{lem:rankgrow}. These bounds allow the three copying equations of Lemma~\ref{lem:duplication} to force exponential growth even when all input equations have nonzero defects. The effective penalty in Lemma~\ref{lem:penalty} is a particular linear relaxation. It should be compared with Kaced and Romashchenko's essentially conditional inequalities \cite{kaced}, Kenig and Suciu's study of exact versus approximate implication \cite{kenig}, and Matveev and Romashchenko's quantitative stability estimates for entropic vectors \cite{matveev}. Our argument does not assert that arbitrary conditional implications admit finite linear penalties, or that general exact multiplication results automatically yield these bounds. The explicit summable error budget is what makes a single inequality computable from the machine or rewriting input.

\paragraph{Database consequences and scope.}
The established reduction in \cite{akks} is already sufficient for the general database consequence of Theorem A. Our direct compilation (Theorem~\ref{thm:compile}) and support-lifting alternative (Appendix~\ref{app:alternative}) provide explicit constructions in the linear case. The weighted expectation identity \eqref{eq:ratio} makes the integer-multiplicity semantics transparent. The contribution of these arguments is their concrete count identities and syntactic guarantees, not a new discovery of the entropy--containment connection; we make no independent priority claim for the support-lifting device. Our attached blocks may share several variables, so the simple junction-tree and join-uniform restrictions in \cite{akks,kllm} are not asserted to hold. The undecidability results of \cite{mo} for generalized query containment do not use the same ordinary-query target as Theorem B.

Both invalidity problems have semidecision procedures. For information inequalities, enumerate rational finite joint laws, approximate the finite entropy sum with certified precision, and stop upon detecting a strict negative value. Density and continuity guarantee that a violation will eventually be detected. For bag containment, enumerate finite domains and natural-number fact weights and compare the exact counts. \begin{corollary}[Arithmetical classification]\label{cor:coRE}
Under effective finite syntactic encodings, unconditional integer-coefficient linear information inequality validity and ordinary Boolean bag-CQ containment are $\Pi^0_1$-complete under computable many-one reductions. The same classification holds for the restricted bag and bag-set versions of Theorem B.
\end{corollary}
\begin{proof}
Take the language of valid, well-formed instances in each case, rejecting malformed codes. Well-formedness of an integer coefficient list and the finite query syntax is decidable. The additional syntactic conditions of Theorem B are decidable by finite inspection and, for the join-tree condition, enumeration of trees on the finitely many atom occurrences. Thus rejection of malformed or nonadmissible codes can be incorporated into the semidecision procedure for the complement. For the restricted bag-set case enumerate finite databases with fact weights in $\{0,1\}$. The preceding semidecision arguments give membership in $\Pi^0_1$ for all four languages.

For hardness, let $K_0$ be the standard halting set of partial recursive program codes on input zero. The universal-machine construction used in the rewriting source proof gives a computable map $f$ with $f(c)$ terminating if and only if $c\in K_0$. Composing $f$ with the compiler of Theorem A gives an admissible inequality valid exactly when $c\notin K_0$. The second source construction gives the same reduction directly. Composing the rewriting compiler with the query construction and private-coordinate encoding of Section~\ref{sec:private} gives an admissible restricted query pair whose bag containment and bag-set containment are each equivalent to $c\notin K_0$. In particular the pair is also admissible for ordinary bag containment. Since $\overline{K_0}$ is $\Pi^0_1$-complete, all the claimed hardness results follow. Equivalently, the corresponding invalidity and noncontainment languages on admissible inputs are $\Sigma^0_1$-complete.
\end{proof}
This is a classical corollary of the effective reductions and semidecision procedures, not an additional separately machine-checked theorem in the companion release. The existing Lean endpoints establish undecidability on admissible inputs; they do not state the upper bounds of Corollary~\ref{cor:coRE}. We make no claims about fixed numbers of variables, fixed relation arities, or coefficient magnitude optimization.

\paragraph{Verification status.}
The companion development \texttt{LIIP82\_R21\_Lean419\_Verified.zip} establishes Theorems A and B end to end in Lean 4.19.0 with Mathlib v4.19.0. It starts from Mathlib's computability theory, proves the specified-word rewriting source undecidable, verifies both directions of the entropy reduction and the ordinary query compiler, and establishes the restricted bag and bag-set consequences. In the namespace \texttt{LIIP82.Coding}, the four final declarations are \texttt{LIIP\_undecidable}, \texttt{ordinary\_bag\_CQ\_undecidable}, \texttt{restricted\_bag\_CQ\_undecidable}, and \texttt{restricted\_bag\_set\_CQ\_undecidable}. The recorded full build and theorem-statement checks succeeded; the axiom audit of each declaration reports only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with no \texttt{sorryAx} or additional source-hardness axiom. The archive includes the source, pinned toolchain, reproduction instructions and build and audit logs.

The second source route (Section~\ref{sec:counter}) is now also verified end to end in the companion extension \texttt{V15\_Counter\_Reduction\_Lean419\_Verified.zip}. It uses the actual finite counter presentation, finite-field halting countermodel, and degree-ten error bound for nonhalting computations. The effective source construction proceeds from Mathlib's universal computation model through a finite-control tape and stack simulation, three-register programs, and standard two-counter machines. The final declaration \texttt{cm2\_source\_unconditional} establishes the source simulation; \texttt{v15\_counter\_manyOne} gives a computable map from partial recursive program codes to admissible inequality codes, with validity equivalent to nonhalting on input zero. The declaration \texttt{undecidable\_via\_v15\_counter} proves Theorem A by this second route. All three are in the namespace \texttt{LIIP82.CounterCore.CM2Bridge} in \texttt{CounterV15Final.lean}. The recorded clean replay completed all 43 extension modules, and the three endpoint declarations report only the same standard Lean axioms as above. The extension reuses the previously verified computability and entropy lemmas, not the first route's undecidability conclusion.

For reproducibility, the indexed companion release \texttt{LIIP82\_Lean419\_Indexed.zip} preserves both original source trees and their logs, and supplies module categories, a declaration index with source locations, direct import dependencies, a theorem-to-paper crosswalk, and replay instructions. Both developments use Lean 4.19.0 and Mathlib v4.19.0 (commit \texttt{c44e0c8ee63ca166450922a373c7409c5d26b00b}). The alternative support-lifting compiler in Appendix~\ref{app:alternative} remains outside the completed formalizations; Theorem B and its restricted consequences are already verified through the direct weighted compiler. The verification reports and the manuscript remain available for independent review. AI tools assisted the development of the proofs, formalization and manuscript.

\paragraph{Reproducibility and clean-build verification.}
On December 15, 2026, a clean GitHub-hosted Linux runner successfully rebuilt the companion development at commit\newline\texttt{1047301a1c83046cff893d1d1a569b6d8af13c15}. The run checked the archive manifest, installed Lean 4.19.0 and the pinned Mathlib revision, built the rewriting development, checked the theorem-statement checks and source and axiom-dependency checks, and replayed all 43 counter modules. The final counter axiom check also passed. The job logs explicitly record the successful build, the verification checks, and the 43-module replay. The seven endpoint declarations depend only on the three standard axioms listed above. The verification workflow was manually dispatched and did not use the supplied historical build logs as a substitute for compilation.

The run record is \href{https://github.com/chuanqian61/LIIP82/actions/runs/49519393630}{GitHub Actions run 49519393630}; the associated artifact is \href{https://github.com/chuanqian61/LIIP82/actions/runs/49519393630/artifacts/16868382908}{lean-verification-logs (16868382908)}. The companion repository is \url{https://github.com/chuanqian61/LIIP82}. Artifact retention and repository access may vary; the archived logs and source packages provide additional reproduction materials. This is a reproducibility check in a fresh external execution environment, not independent expert peer review or certification that the formal definitions match every intended informal statement.

\paragraph{Correspondence with formalized theorems.}
Table~\ref{tab:crosswalk} lists the principal declarations implementing each critical stage. The mapping is by mathematical responsibility rather than a claim of identical proof scripts: for example, the exponent-eleven budget uses a finite polynomial potential in Lean instead of the generating-series argument in Lemma~\ref{lem:penalty}. The degree-ten route has its own corresponding budget. Appendix~\ref{app:alternative} and Corollary~\ref{cor:coRE} remain outside the completed formalization. A more granular file-and-line index is supplied alongside this revision.
\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}p{0.29\linewidth}p{0.63\linewidth}@{}}
\toprule
Paper responsibility & Lean declaration(s), short names\\
\midrule
Lemmas~\ref{lem:ak}--\ref{lem:path} & \texttt{ak\_finite\_approx}, \texttt{ak\_extension}, \texttt{short\_path\_bound}\\
Lemma~\ref{lem:compose} & \texttt{product\_exists}\\
Lemma~\ref{lem:algebra} & \texttt{product\_distance}, \texttt{product\_associative}\\
Lemma~\ref{lem:interval}, Cor.~\ref{cor:trees} & \texttt{split\_graded}, \texttt{compare\_graded}\\
Lemmas~\ref{lem:rank}--\ref{lem:rankgrow} & \texttt{rank\_endpoint}, \texttt{rank\_product}, \texttt{robust\_rank}\\
Lemmas~\ref{lem:duplication}--\ref{lem:penalty} & \texttt{rank\_prefix\_of\_step}, \texttt{finite\_prefix\_compression}\\
Theorem A (rewriting) & \texttt{nontermination\_valid}, \texttt{termination\_invalid}, \texttt{LIIP\_undecidable}\\
Theorem A (counter) & \texttt{cm2\_source\_unconditional}, \texttt{v15\_counter\_manyOne}, \texttt{undecidable\_via\_v15\_counter}\\
Theorem~\ref{thm:compile}, Theorem B & \texttt{compile\_counting}, \texttt{valid\_contains}, \texttt{invalid\_counterexample}, \texttt{compiler\_correct}, \texttt{ordinary\_bag\_CQ\_undecidable}\\
\bottomrule
\end{tabular}
\caption{Main proof responsibilities and formalization entry points.}\label{tab:crosswalk}
\end{table}
\clearpage

\appendix
\section{Alternative compilation by finite records and support lifting}\label{app:alternative}
This appendix retains the distinct database-side mechanism of the finite-record route. The capacity cone in Lemma~\ref{lem:types} and the almost-entropic cone are identical, so the input inequality proved in Section~\ref{sec:reduction} can be used without repeating a separate five-endpoint rank calculus or a second error budget. The following argument does not use the weighted expectation identity \eqref{eq:ratio}. It is an alternative compilation of the same inequality, not an independent proof of the rewriting-to-inequality reduction.

\begin{theorem}[Finite-record compilation and support lifting]\label{thm:support}
For every inequality \eqref{eq:phi} there are effectively constructed Boolean conjunctive queries $A,B_*$, both with join trees, such that $A\subseteq_{\rm bag} B_*$ if and only if the inequality is valid on all finite equal-fiber capacity vectors (equivalently, on all finite entropy vectors).
\end{theorem}
\begin{proof}
Use the same schema, block $T$ and query $Q$ as in Theorem~\ref{thm:compile}. For a vacuous empty index set take identical queries. Otherwise define $P_0$ using $q+1$ copies of $R$, with root and attachments sharing precisely $V_j$ as in \eqref{eq:P}, but \emph{without} the $P_i$ guards within these blocks. Include just one independent private atom $P_i(t^{(i)})$ per positive occurrence. Thus
\[
 P_0=\bigwedge_{j=0}^q R(x_F^{(j)})\land
       \bigwedge_{i=1}^p P_i(t^{(i)}).
\]
The root-attachment star and independent private atoms give a join tree. For now consider only set databases, with Boolean weights but multiplicity counting of satisfying assignments.

Suppose the inequality is valid. Fix any finite set database $D$, and write $\Omega$ for the set of assignments satisfying $T$ in $D$. If $\Omega$ is empty, $Q(D)=0$. Otherwise $Q(D)=|\Omega|^{q+1}$. The coordinatewise direct power $D^m$ satisfies $P_0(D^m)=P_0(D)^m$, since an assignment in the product database is precisely an ordered $m$-tuple of assignments in $D$. Partition $\Omega^m$ into full type classes, and choose a largest class $W$. There are at most $(m+1)^{|\Omega|}$ classes, whence
\[
 |W|\ge |\Omega|^m/(m+1)^{|\Omega|}.
\]
By Lemma~\ref{lem:types}, all projection fibers of $W$ are equal. Every element of $W$ satisfies $T$ in $D^m$. Choose a root in $W$, choose each attached tuple in its fiber over the corresponding $V_j$, and independently choose the private $P_i$ tuples in $\pi_{U_i}W$. These choices give actual satisfying assignments for $P_0$ in $D^m$ and are uniquely recoverable from the assignment; a fully shared attachment has exactly one possible choice. Therefore
\[
 P_0(D)^m\ge |W|^{q+1}
 \frac{\prod_i |\pi_{U_i}W|}{\prod_j |\pi_{V_j}W|}
 \ge |W|^{q+1}.
\]
Taking $m$th roots and letting $m$ tend to infinity proves $Q(D)\le P_0(D)$ for every set database.

Conversely, if the inequality is invalid, Lemma~\ref{lem:types} and continuity yield a finite nonempty equal-fiber relation $W$ with strictly negative capacity sum (equivalently use the negative-average argument in Theorem~\ref{thm:compile}). Set $R=W$ and $P_i=\pi_{U_i}W$ with weight one. Then every root and attached tuple must be in $W$, and the preceding counting identity is exact. Its projection ratio is strictly less than one, so $Q(D)>P_0(D)$.

It remains to lift set inputs to arbitrary bags; this is not accomplished by simply dropping the guards in the direct weighted compiler. Let $Q^{[2]}$ be the query formed by repeating every atom occurrence of $Q$ twice on the same variables. Let $A$ be two variable-disjoint copies of $Q$, and let $B_*$ be the conjunction of variable-disjoint $P_0$ and $Q^{[2]}$. For a bag database $D$, let $D_0$ be its support database and let $w_f$ be the weight product of an assignment $f$ of $Q$ on $D_0$. Then
\[
 A(D)=\Big(\sum_f w_f\Big)^2,
 \qquad B_*(D)=P_0(D)\sum_f w_f^2.
\]
If set-input containment holds, Cauchy--Schwarz, followed by integrality of positive weights, yields
\[
 A(D)\le Q(D_0)\sum_f w_f^2
 \le P_0(D_0)\sum_f w_f^2\le B_*(D).
\]
If there is a set counterexample, take its weights to be one. There $Q(D)>P_0(D)\ge0$, so $A(D)=Q(D)^2>P_0(D)Q(D)=B_*(D)$. Thus the lifted bag containment is equivalent to the set-input comparison, and hence to the original inequality. Duplicating an atom preserves a join tree by adding the duplicate adjacent to the original occurrence; variable-disjoint conjunctions preserve join trees as well. Proposition~\ref{prop:private} gives the same syntactic restrictions as Theorem B.
\end{proof}

The two compilations have different structures: the direct compiler keeps guards in every attached block and uses integer weights throughout, while this compiler first counts actual finite records in set databases and then squares assignment weights. Applying either to the output of Section~\ref{sec:reduction} or Section~\ref{sec:counter} proves Theorem B. In particular this appendix supplies no further undecidability source beyond the two source constructions in the body.


\small\begin{thebibliography}{99}
\bibitem{cv} S. Chaudhuri and M. Y. Vardi. Optimization of real conjunctive queries. In \emph{Proceedings of PODS}, pp. 59--70, 1993. \href{https://doi.org/10.1145/153850.153856}{doi:10.1145/153850.153856}.
\bibitem{ms} Y. Matiyasevich and G. S\'enizergues. Decision problems for semi-Thue systems with a few rules. \emph{Theoretical Computer Science}, 330(1):145--169, 2005. \href{https://doi.org/10.1016/j.tcs.2004.09.016}{doi:10.1016/j.tcs.2004.09.016}.
\bibitem{halava} V. Halava, Y. Matiyasevich, and R. Niskanen. Small semi-Thue system universal with respect to the termination problem. \emph{Fundamenta Informaticae}, 2017. \href{https://doi.org/10.3233/FI-2017-1559}{doi:10.3233/FI-2017-1559}.
\bibitem{dudenhefner} A. Dudenhefner. Certified decision procedures for two-counter machines. In \emph{FSCD}, LIPIcs 228, 16:1--16:18, 2022. \href{https://doi.org/10.4230/LIPIcs.FSCD.2022.16}{doi:10.4230/LIPIcs.FSCD.2022.16}.
\bibitem{csirmaz} L. Csirmaz. Revisiting the stability of the Ingleton inequality: a tropicalization-free approach. \emph{Mathematics}, 14(16):3015, 2026. \url{https://www.mdpi.com/2227-7390/14/16/3015}.
\bibitem{akks} M. Abo Khamis, P. G. Kolaitis, H. Q. Ngo, and D. Suciu. Bag query containment and information theory. In \emph{Proceedings of PODS}, 2020. \href{https://arxiv.org/abs/1906.09727}{arXiv:1906.09727}.
\bibitem{li} C. T. Li. Undecidability of network coding, conditional information inequalities, and conditional independence implication. \emph{IEEE Transactions on Information Theory}, 69(6):3493--3510, 2023. \href{https://doi.org/10.1109/TIT.2023.3247570}{doi:10.1109/TIT.2023.3247570}.
\bibitem{hannula} M. Hannula. Information inequality problem over set functions. In \emph{ICDT}, LIPIcs 290, 2024. \href{https://doi.org/10.4230/LIPIcs.ICDT.2024.19}{doi:10.4230/LIPIcs.ICDT.2024.19}.
\bibitem{km} G. Konstantinidis and F. Mogavero. Bag containment of join-on-free queries. In \emph{ICDT}, LIPIcs 328, 5:1--5:18, 2025. \href{https://doi.org/10.4230/LIPIcs.ICDT.2025.5}{doi:10.4230/LIPIcs.ICDT.2025.5}.
\bibitem{kllm} G. Konstantinidis, X. Li, and F. Mogavero. Attacking Diophantus: Special cases of bag containment. Preprint, 2026. \href{https://arxiv.org/abs/2609.30956}{arXiv:2609.30956}.
\bibitem{yashfe} G. Yashfe. On the recognition problem for limits of entropy functions. Preprint, 2025. \href{https://arxiv.org/abs/2509.06302}{arXiv:2509.06302}.
\bibitem{pippenger} N. Pippenger. What are the laws of information theory. In \emph{1986 Special Problems on Communication and Computation Conference}, pp. 3--5, 1986.
\bibitem{zy} Z. Zhang and R. W. Yeung. On characterization of entropy function via information inequalities. \emph{IEEE Transactions on Information Theory}, 44(4):1440--1452, 1998. \href{https://doi.org/10.1109/18.681320}{doi:10.1109/18.681320}.
\bibitem{akksdec} M. Abo Khamis, P. G. Kolaitis, H. Q. Ngo, and D. Suciu. Decision problems in information theory. In \emph{ICALP}, LIPIcs 168, 106:1--106:20, 2020. \href{https://doi.org/10.4230/LIPIcs.ICALP.2020.106}{doi:10.4230/LIPIcs.ICALP.2020.106}.
\bibitem{chan} T. H. Chan. A combinatorial approach to information inequalities. \emph{Communications in Information and Systems}, 1(3):241--254, 2001. \href{https://intlpress.com/site/pub/files/_fulltext/journals/cis/2001/0001/0003/CIS-2001-0001-0003-a001.pdf}{Publisher's article}.
\bibitem{herrmann} C. Herrmann. On the undecidability of implications between embedded multivalued database dependencies. \emph{Information and Computation}, 122:221--235, 1995. \href{https://www.sciencedirect.com/science/article/pii/S0890540185711480}{Publisher's article}.
\bibitem{kaced} T. Kaced and A. Romashchenko. Conditional information inequalities for entropic and almost entropic points. \emph{IEEE Transactions on Information Theory}, 59(11):7149--7167, 2013. \href{https://doi.org/10.1109/TIT.2013.2274614}{doi:10.1109/TIT.2013.2274614}.
\bibitem{kenig} B. Kenig and D. Suciu. Integrity constraints revisited: From exact to approximate implication. \emph{Logical Methods in Computer Science}, 18(1), 2022. \href{https://doi.org/10.46298/lmcs-18(1:5)2022}{doi:10.46298/lmcs-18(1:5)2022}.
\bibitem{ky} L. K\"uhne and G. Yashfe. On entropic and almost multilinear representability of matroids. \emph{Duke Mathematical Journal}, 175(8):1363--1451, 2026. \href{https://doi.org/10.1215/00127094-2025-0047}{doi:10.1215/00127094-2025-0047}.
\bibitem{mo} J. Marcinkowski and M. Orda. Bag semantics conjunctive query containment. Four small steps towards undecidability. \emph{Proceedings of the ACM on Management of Data}, 2(2), article 103, 2024. \href{https://doi.org/10.1145/3651604}{doi:10.1145/3651604}; \href{https://arxiv.org/abs/2503.18003}{arXiv:2503.18003}, 2025.
\bibitem{matveev} R. Matveev and A. Romashchenko. Structural properties of entropic vectors and stability of the Ingleton inequality. \href{https://arxiv.org/abs/2512.02767}{arXiv:2512.02767}, 2025.
\bibitem{mergen} G. Mergen. Undecidability of strict linear information inequalities, exact matroid-face penalties, and uniform hierarchy-collapse equivalences. Working preprint, December 2026. \href{https://www.gokhanmergen.com/agentic-information-theory/papers/strict-linear-iip-undecidability.html}{Project manuscript page} (consulted December 15, 2026).
\bibitem{franks} B. Franks. The information inequality problem is undecidable. Preprint and Lean development, December 2026. \href{https://github.com/brofranks/math/commit/038bfc42fad22190f458a4e66233c69429cdc0ef}{Repository commit 038bfc4} (as recorded in the related-work notes).
\bibitem{chen} R. Chen. Undecidability of bag query containment and unconditional linear information inequalities. Preprint, 2026. \href{https://arxiv.org/abs/2612.24918v1}{arXiv:2612.24918v1}.
\bibitem{klm2026} G. Konstantinidis, X. Li, and F. Mogavero. Diophantus strikes back: Undecidability of bag containment. Preprint, 2026. \href{https://arxiv.org/abs/2612.33121}{arXiv:2612.33121}.
\end{thebibliography}
\end{document}